\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\fp}{\operatorname{fp}}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\oG}{o_{\mathrm G}}
\newcommand{\oC}{o_{\mathrm C}}
\newcommand{\oL}{o_{\mathrm L}}
\newcommand{\cl}{\underline{c}}
\newcommand{\cu}{\overline{c}}
\newcommand{\lc}{\lceil}
\newcommand{\rc}{\rceil}
\newcommand{\lf}{\lfloor}
\newcommand{\rf}{\rfloor}

\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}

\title{More mutants, or fitter mutants, can lose:\\
the mixed Birth--death/death--Birth Moran process}
\author{Zackary Loevseth\\[2pt]
\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
In the $\lambda$-mixed Moran process on a graph every step is a Birth--death
step with probability $\lambda$ and a death--Birth step otherwise.  Under each
of the two pure rules the fixation probability of the mutants does not decrease
when their fitness $r$ or the set from which they start grows, and for fixed $r$
the mean absorption time is polynomial on every graph.  Brewster, Huang,
Mitzenmacher and Nowak wrote that they believe that both monotonicity properties
persist for the mixed process, and asked for bounds on its absorption time on
general graphs.  We show that both monotonicity properties fail for every fixed
$\lambda\in(0,1)$ other than $1/2$.  For explicit ranges of $r_1<r_2$ there are a
graph and sets $S_1\subset S_2$, which differ in few vertices, such that the
mutants take over with probability close to $1$ from $S_1$ at fitness $r_2$ and
from $S_2$ at fitness $r_1$, but die out with probability close to $1$ from $S_2$
at fitness $r_2$.  So a few more mutants, or a higher fitness, can turn an almost
certain win into an almost certain loss.  For $r$ as close to $1$ as we like a
single additional mutant can lower the fixation probability, on trees of maximum
degree $4$, whereas on each fixed graph, for each fixed $\lambda>0$, both
monotonicity properties hold for all $r\ge1$ close enough to $1$.  For the
absorption time, Senge showed recently that at $r=1$, and for $r$ in a small
interval around $1$, its mean can be exponential in the number of vertices,
already on trees of maximum degree $4$.  We had found this independently, with
other constants; we show in addition that for the same $\lambda$ the mean absorption
time can be exponential for all $r$ in an explicit interval $[1,R(\lambda))$, where
$R(\lambda)\to\infty$ as $\lambda\to0$ or $\lambda\to1$.  The statements for $r=1$ and for $r$ close to $1$ have formal proofs in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let $G$ be a connected graph with $N\ge2$ vertices, undirected, unweighted and
without loops or multiple edges.  Every vertex carries an individual, which is a
mutant of fitness $r>0$ or a resident of fitness $1$.  Two rules are commonly
used to let such a population evolve \cite{LHN05,OHLN06}.  In a
\emph{Birth--death} (Bd) step an individual is chosen for reproduction with
probability proportional to its fitness, and its type replaces the type of a
uniformly random neighbour.  In a \emph{death--Birth} (dB) step a uniformly
random individual dies, and its place is taken by the type of one of its
neighbours, chosen with probability proportional to fitness.  Results for the two
rules often differ, and real populations need not follow either of them.  Mixtures of
the two rules appear in \cite{ZKDH13,TPCN20}.  Brewster, Huang, Mitzenmacher and
Nowak \cite{BHMN26,BHMN26b} studied absorption and fixation for the
\emph{$\lambda$-mixed Moran process}: every step is, independently of
everything else, a Bd step with probability $\lambda$ and a dB step with
probability $\delta=1-\lambda$.

The process stops when only one type is left.  The number $T$ of steps until then
is the \emph{absorption time}.  We write $\fp^{r}(S)$ for the \emph{fixation
probability}, the probability that the mutants take over the whole graph when
they start from the set $S$ of vertices.  Two facts are basic for each of the
pure rules $\lambda=1$ and $\lambda=0$.
\begin{itemize}
\item \emph{Fixation is monotone.}  $\fp^r(S)$ does not decrease when $r$ grows
or when vertices are added to $S$; see \cite[Theorem~6]{DGRS16} for Bd,
\cite[Lemma~4]{DKPT22} for the set under dB, and \cite[Section~1]{BHMN26} for $r$.
\item \emph{Absorption is fast.}  For fixed $r$ the mean absorption time is at most
polynomial in $N$, on every graph and from every set; see \cite{DGMRSS14} for Bd,
\cite{DKPT22} for dB with $r\ne1$, and Theorem~\ref{thm:dichotomy} for $r=1$.
\end{itemize}
For the mixed process Brewster et al.\ proved polynomial bounds on the mean absorption time for fixed $r$ in several
cases: for $\lambda=1/2$ on every graph, and for all $\lambda$ on graphs with at most two different degrees, on
graphs whose largest degree is at most $\sqrt r$ times the smallest, and, if $r>1$, with high probability on
Erd\H{o}s--R\'enyi random graphs whose mean degree is of larger order than $\log N$.  They also proved
the inequality $\fp^{r}(S)\ge\fp^{1}(S)$ for $r\ge1$, all $\lambda$ and all
graphs.  They asked for analogous bounds on general graphs, ``as in the
pure Bd and dB cases'' \cite[Section~7]{BHMN26}, and wrote: ``We believe that one
could prove a stronger statement that the fixation probability is monotone in $r$
and the current set $S$'' \cite[after Theorem~2.4]{BHMN26}.

We show that for every $\lambda\in(0,1)$ other than $1/2$ the mixed process has
neither property.  As far as we know, the failure of monotonicity has not been shown before.  That absorption can be exponentially slow
was shown first by Senge \cite{Sen26}, for $r=1$ and for $r$ in a small interval around $1$; we prove
it for all $r$ in an explicit interval (Section~\ref{sec:results}).

\subsection{Results}\label{sec:results}

We begin with the fixation probability.  Put
\[
 \beta(r)=\bigl(r+\sqrt{r^2-1}\,\bigr)^2 ,
\]
an increasing function with $\beta(1)=1$.  We call $r>1$ \emph{admissible} for
$\lambda$ if
\begin{equation}\label{eq:admissible}
 \beta(r)<\frac{\delta}{\lambda}\quad\text{in the case }\lambda<\tfrac12,\qquad
 r\,\beta(r)<\frac{\lambda}{\delta}\quad\text{in the case }\lambda>\tfrac12 .
\end{equation}
For every $\lambda\in(0,1)$ other than $1/2$ the admissible $r$ form an interval
$(1,r_{\max}(\lambda))$ with $r_{\max}(\lambda)>1$, and $r_{\max}(\lambda)\to\infty$ when
$\lambda\to0$ or $\lambda\to1$.  For $\lambda<1/2$ one has
$r_{\max}(\lambda)=1/(2\sqrt{\lambda\delta})$.

\begin{theorem}[more mutants can lose]\label{thm:more}
Let $\lambda\in(0,1)$, $\lambda\neq1/2$, let $r$ be admissible and $\eps>0$.  There are
a connected graph and sets $S\subset S'$ of vertices with
\[
 \fp^r(S)\ge1-\eps\qquad\text{and}\qquad \fp^r(S')\le\eps .
\]
\end{theorem}

\begin{theorem}[both failures on one graph]\label{thm:both}
Let $\lambda\in(0,1)$, $\lambda\neq1/2$, let $r_2$ be admissible, $1<r_1<r_2$,
$\beta(r_2)<r_2\,\beta(r_1)$, and $\eps>0$.  There is a constant $C$ such that for arbitrarily large $N$
there are a connected graph on $N$ vertices and sets $S_1\subset S_2$ of vertices with
$|S_2\setminus S_1|\le C(\log N)^2$ and
\[
 \fp^{r_2}(S_1)\ge1-\eps,\qquad \fp^{r_1}(S_2)\ge1-\eps,\qquad \fp^{r_2}(S_2)\le\eps .
\]
\end{theorem}

So on one and the same graph a few additional mutants turn an almost certain win
into an almost certain loss, and so does raising the fitness from $r_1$ to $r_2$.
The condition $\beta(r_2)<r_2\beta(r_1)$ holds for all $r_1<r_2$ close enough to
$r_2$; for large $r_2$ it says roughly that $r_1>\sqrt{r_2}$.
Theorem~\ref{thm:more} follows from Theorem~\ref{thm:both}; we prove it separately
because its graph is much simpler.

The graphs in Theorems~\ref{thm:more} and~\ref{thm:both} are huge.  Close to neutrality the
monotonicity in the starting set fails on much simpler graphs; in our examples the change is
tiny.

\begin{theorem}[fitness close to $1$]\label{thm:near}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\lambda\in(0,1)$, $\lambda\neq1/2$, and $\eps>0$.  For all large enough $N$
there are a tree on $N$ vertices with maximum degree at most $4$, a set $Y$ of
vertices, a vertex $v\notin Y$ and a fitness $1<r<1+\eps$ with
$\fp^r(Y\cup\{v\})<\fp^r(Y)$.
\item Let $0<\lambda\le1$ and let $G$ be a connected graph.  There is $r_0>1$ such that for
$1\le r\le r_0$ the fixation probability on $G$ increases strictly whenever a vertex is
added to the starting set, and increases strictly with $r$ for every starting set other
than $\emptyset$ and the set of all vertices.
\end{enumerate}
\end{theorem}

By (a), for fixed $\lambda\in(0,1)$ other than $1/2$ no $r_0>1$ works in (b) for all graphs at once.
In the other direction, Zeng \cite{Zen26} proved that on complete bipartite graphs, and on complete
multipartite graphs whose parts have equal size, the fixation probability does not decrease when $r>0$ or the
starting set grows, for every $\lambda$.  So examples need other graphs.

Mixed updating can also suppress selection down to the smallest possible order.  By
\cite[Theorems~2.3 and~2.4]{BHMN26}, for $r\ge1$ one mutant at a uniformly random
vertex has fixation probability at least $1/N$ on every graph.

\begin{corollary}\label{cor:suppress}
Let $\lambda\in(0,1)$, $\lambda\neq1/2$, and let $r$ be admissible.  There are a constant $C$
and connected graphs with bounded degrees and $N\to\infty$ vertices on which one mutant at
a uniformly random vertex takes over with probability at most $C/N$.
\end{corollary}

We turn to the absorption time.  Here Senge \cite{Sen26} was first.  In a note that appeared on
28~December 2026 he proved, for every fixed $\lambda\in(0,1)$ other than $1/2$: at $r=1$ the largest mean absorption
time over the connected graphs on $N$ vertices is $e^{\Theta(N)}$, with explicit bounds on both sides, and the lower bound holds
already on trees of maximum degree $4$; it stays exponential on these trees for all $r$ in a small interval around
$1$, where some single mutants also have exponentially small fixation probability; on graphs in which the vertices of
degree at least $2$ have at most two different degrees it is $O(N^4)$ for every fixed $r$; and on trees at $r=1$ the
exponential rate is given by an explicit optimisation problem.  He lists the fixed $r$ outside a small neighbourhood of
$1$ as open.  So what Theorems~\ref{thm:trees} and~\ref{thm:dichotomy} below say about these $\lambda$ was shown first by him.  We
found them on 22~December 2026, without knowing of his work, but his note was public first, and the priority for
exponentially slow absorption at $r=1$ and near $r=1$ is his.  Both proofs use the same drift of an ancestral
line along a path on which three degrees repeat (Section~\ref{sec:why}).  We keep the two theorems with their short proofs for three
reasons: the trees are used again for Theorem~\ref{thm:near}, the constants are
explicit, and both have formal proofs.  Theorem~\ref{thm:slow} has no counterpart there: it gives exponentially slow absorption for all
$1\le r<R(\lambda)$, and $R(\lambda)\to\infty$ as $\lambda\to0$ or $\lambda\to1$.

\begin{theorem}\label{thm:trees}
Let $\lambda\in(0,1)$, $\lambda\ne1/2$, and $r=1$.  For every $N\ge17$ there are a
tree on $N$ vertices with maximum degree at most $4$ and a starting set for which
\[
 \E[T]\ \ge\ \tfrac N2\,\gamma^{\lf (N-5)/12\rf},\qquad
 \gamma=1+\frac{\Lambda(1-\Lambda)(2\Lambda-1)}{(4-\Lambda)(3-\Lambda)(1+\Lambda)}>1,
 \quad \Lambda=\max(\lambda,1-\lambda).
\]
If the process on this tree starts from one mutant at a uniformly random vertex,
then $\E[T]\ge \frac1N\gamma^{\lf (N-5)/12\rf}$.
\end{theorem}

\begin{theorem}\label{thm:dichotomy}
Let $r=1$.  The largest mean absorption time over all connected graphs on $N$
vertices and all starting sets is at most $N^6/8$ for $\lambda\in\{0,1\}$, at most
$N^4/8$ for $\lambda=1/2$, and $e^{\Theta(N)}$ for every other $\lambda\in(0,1)$.
\end{theorem}

That the time is polynomial in the three exceptional cases was known: see \cite{DGMRSS14} for
$\lambda=1$ and \cite[Theorem~3.3]{BHMN26} for $\lambda=1/2$; for $\lambda=0$ the process is the voter model,
and the largest mean absorption time from one uniformly random mutant, over all connected graphs on $N$ vertices, is of exact order $N^3$
\cite{Cor26}.  We give explicit constants with one short proof for the three cases, because it also
gives the exponential upper bound for the other $\lambda$.

\begin{theorem}[absorption can be slow under selection]\label{thm:slow}
Let $\lambda\in(0,1)$, $\lambda\ne1/2$, and let $1\le r<R(\lambda)$, where
$R(\lambda)>1$ solves $\beta(R)/R=\delta/\lambda$ if $\lambda<1/2$, and
$R(\lambda)=1/(2\sqrt{\lambda\delta})$ if $\lambda>1/2$.  There are $\alpha>0$, a
degree bound, and connected graphs with $N\to\infty$ vertices and starting sets for
which $\P(T\le e^{\alpha N})\le e^{-\alpha N}$.
\end{theorem}

\subsection{Why this happens}\label{sec:why}

Follow the ancestry of an individual back in time.  At $r=1$ its ancestral line is a
random walk on the graph.  A dB step moves the line to a uniformly random neighbour, a Bd
step moves it to a neighbour $x$ with a rate proportional to $1/d_x$, where $d_x$ is the
degree.  Each of the two walks alone is reversible with polynomial weights,
proportional to $d_x$ and to $1/d_x$, but the mixture has other weights.  On a long path in a tree,
along which the degrees repeat $4,3,2,4,3,2,\dots$, the line has a drift, because the
products of the jump rates in the two directions around such a cycle of three degrees
are different unless $\lambda\in\{0,1/2,1\}$ (see \eqref{eq:cycle}).  So the
stationary weights grow exponentially along the path.  If two such paths leave one vertex and
the lines drift outwards on both, then the two ends hardly influence each other, and two
types that hold one end each coexist for a time whose mean is exponentially long.  This is
Theorem~\ref{thm:trees}.

For $r>1$ a second effect comes in.  In a Bd step the individuals compete for
reproduction in the whole population, so the rate at which a given individual gives birth is
divided by the total fitness, which grows with the number of mutants.  A dB step is a
local competition and does not feel mutants elsewhere.  So a mutant far away changes the
balance between the two rules, and with it the direction of the drift.  We build graphs
with a region (the \emph{core}) in which mutants tend to grow in number while they are rare in the whole population, but tend to
die out once most of the population is mutant.  If the mutants start in the core only, they very probably win.  If
they also hold a large part of the graph that hardly matters for fixation (the \emph{guard}), they very probably lose the core
first and everything later.  This is Theorem~\ref{thm:more}.  For Theorem~\ref{thm:both} we add a
small region (the \emph{launcher}) in which mutants tend to die out at fitness $r_1$ and to grow at
fitness $r_2$, and from which they can fill a large part of the graph that hardly matters for fixation.  Fitter
mutants very probably fill it, and this is what costs them the core.

Only the total fitness in the Bd step is responsible for the two failures of monotonicity: if
every mutant gave birth at rate $\lambda r$ and every resident at rate $\lambda$, with deaths
at rate $\delta$ at every vertex, then the obvious coupling would make the fixation
probability monotone in $r$ and in the starting set.  This is the difficulty described in
\cite[Remark~A.1]{BHMN26}.  Slow absorption has another reason; it occurs already at $r=1$.

\subsection{Limits, and what is open}\label{sec:open}

\emph{The case $\lambda=1/2$.}  Here the mean absorption time is $O_r(N^4)$ on every graph
\cite[Theorem~3.3]{BHMN26}.  We show that for $1\le r\le e^{2/(N(N-1))}$ one more mutant always raises the fixation
probability, and so does every larger fitness, also one beyond this range (Proposition~\ref{prop:half}).  Outside this range we do not know whether one more
mutant always helps, nor whether the fixation probability always increases between two values of $r$.  Our constructions for $r>1$ in
Sections~\ref{sec:strips}--\ref{sec:both} need that $\delta/\lambda$ or $\lambda/\delta$ is greater than $\beta(r)/r$, $\beta(r)$ or $r\beta(r)$, depending on the theorem
and on the sign of $\lambda-1/2$, and those in Sections~\ref{sec:neutral} and~\ref{sec:near} need that the factor $\gamma$ of Theorem~\ref{thm:trees}
is not $1$.  At $\lambda=1/2$ both ratios and this factor are $1$.

\emph{Large fitness.}  For $r$ beyond the ranges above we only know the following.  If
$r\ge\varrho^2$, where $\varrho$ is the largest ratio of the degrees of two adjacent
vertices, then the mean absorption time is at most $N^6$ and the fixation probability is at least
$\sum_{x\in S}d_x/\sum_xd_x$ (Proposition~\ref{prop:ratio}).  Is there for every
$\lambda$ a constant $r(\lambda)$ such that absorption is polynomial on every graph for
$r\ge r(\lambda)$?

\emph{Small examples.}  The proofs of Theorems~\ref{thm:more}, \ref{thm:both} and~\ref{thm:slow} give astronomically large
graphs.  As an illustration we simulated the mechanism of Theorem~\ref{thm:more} event by event on a much smaller
layered graph, which has weighted edges and so is not covered by our theorems (Remark~\ref{rem:sim}).  It has $454{,}510$ vertices, $\lambda\approx0.0133$ and
$r=4$.  Mutants started from $10{,}617$ vertices took over in $190$ of $200$ runs.
When $441{,}084$ further vertices were mutants at the start, they took over in none of $200$
runs.  Example~\ref{ex:tree} is a tree with $2671$ vertices on which one more mutant lowers the fixation probability, but there the
fitness is $1+2\cdot10^{-9}$ and the change is less than $10^{-13}$.  On the other side, a computation over a grid of values of $\lambda$ and $r$ found no failure of monotonicity on
any connected graph with at most $8$ vertices (see the end of the paper).  How small can an example be?

\emph{Other questions of \cite{BHMN26}.}  We do not treat directed or weighted graphs or
amplifiers of selection, and we do not improve the bounds for the pure rules.  For the pure Bd process with fixed $r\ne1$, started from one
uniformly random mutant, nearly tight bounds on the largest mean absorption time are in \cite{GLR20}.  For the pure dB process with
fixed $r>1$ and the same start the best general bound that we know is $O_r(N|E|)$ steps \cite{Cor26}, and the exact order of the largest mean absorption time is open.

\subsection{Organisation}

Section~\ref{sec:tools} sets up the process and three general tools.
Section~\ref{sec:neutral} treats equal fitness and Section~\ref{sec:near} fitness close to
$1$; both are short and do not need the rest.  Section~\ref{sec:strips} builds the layered
graphs behind Theorems~\ref{thm:slow}, \ref{thm:more} and~\ref{thm:both}, which are proved in
Sections~\ref{sec:slow}, \ref{sec:more} and~\ref{sec:both}; Section~\ref{sec:density} contains the estimates that show that mutants
fill a region.  Section~\ref{sec:further} contains the proof of Corollary~\ref{cor:suppress},
Proposition~\ref{prop:ratio} on large fitness and Proposition~\ref{prop:half} on $\lambda=1/2$.
\section{The process and three tools}\label{sec:tools}

\subsection{Rates}

Let $V$ be the vertex set, $d_x$ the degree of $x$ and $\sigma_x=\sum_{y\sim x}1/d_y$.
From now on $r\ge1$.  A \emph{state} is the set $S\subseteq V$ of the mutants.  The total fitness is
$N+(r-1)|S|$, and we write
\[
 c(S)=\frac{N}{N+(r-1)|S|}\in[1/r,1].
\]
Let $m_w$ be the number of mutant neighbours of $w$.  By an \emph{update} $x\to w$ of
neighbours $x,w$ we mean that $w$ takes the type of $x$.

We let the steps happen at the points of a Poisson process of rate $N$, and let them go on without effect after absorption.  This changes no
fixation probability, and the number of steps up to time $t$ is a Poisson variable with mean $Nt$.
In Sections~\ref{sec:neutral} and~\ref{sec:near} we count steps; everywhere else ``time'' is the
time of this clock.  In it the update $x\to w$ has the rate
\begin{equation}\label{eq:rates}
\begin{aligned}
 &\frac{\lambda rc}{d_x}+\frac{\delta r}{d_w+(r-1)m_w}
 \in\Bigl[\frac\lambda{d_x}+\frac\delta{d_w},\ r\Bigl(\frac\lambda{d_x}+\frac\delta{d_w}\Bigr)\Bigr]
 &&\text{if $x$ is a mutant},\\
 &\frac{\lambda c}{d_x}+\frac{\delta}{d_w+(r-1)m_w}
 \ \le\ \frac\lambda{d_x}+\frac\delta{d_w}
 &&\text{if $x$ is a resident},
\end{aligned}
\end{equation}
with $c=c(S)$; for the lower bound in the first line use $rc\ge1$ and $m_w\le d_w$.

\subsection{Equal fitness: ancestral lines}\label{sec:lines}

At $r=1$ the updates $x\to w$ are independent Poisson processes of rate
$\lambda/d_x+\delta/d_w$, whatever the state is.  So the type of $w$ at time $t$ is the type at
time $t-u$ of the vertex $X_u$, where the \emph{line} $X$ starts at $X_0=w$ and
\begin{equation}\label{eq:line}
 X\ \text{jumps from a vertex $y$ to a neighbour $x$ at rate}\quad
 \frac{\lambda}{d_x}+\frac{\delta}{d_y}.
\end{equation}
Two lines that start at different vertices move independently until one of them jumps onto the
other; from then on they agree.  The line is an irreducible Markov chain.  Let $\pi$ be its
stationary law, and $\pi(S)=\sum_{x\in S}\pi(x)$.  Then $\pi(S_t)$ is a martingale, and
therefore
\begin{equation}\label{eq:fpneutral}
 \fp^1(S)=\pi(S).
\end{equation}

\begin{lemma}[neutral comparison {\cite[Theorem~2.4]{BHMN26}}]\label{lem:compare}
Let $r\ge1$ and $Z_0\subseteq S_0$.  The process $S$ with fitness $r$ and the process $Z$ with
fitness $1$ can be run together such that $Z_t\subseteq S_t$ for all $t$.  Hence
$\fp^r(S)\ge\pi(S)$.
\end{lemma}

\begin{proof}
Let both processes make the same kind of step.  In a dB step let the same vertex $w$ die.  The
process $Z$ picks a mutant with probability $a=|N(w)\cap Z|/d_w$, and $S$ picks one with
probability $\varphi_r(a')$, where $a'=|N(w)\cap S|/d_w\ge a$ and
$\varphi_r(x)=rx/(1+(r-1)x)\ge x$.  Couple the two choices such that a mutant in $Z$ forces a mutant in $S$.
In a Bd step let $Z$ pick a uniform vertex $u$.  If $u\in S$, let $S$ pick $u$ too.  If
$u\notin S$, let $S$ pick $u$ with probability $c$, and otherwise a uniform vertex of $S$.
This gives the right law for $S$, since every mutant needs the probability $rc/N$ and
$|S|(rc-1)/N=(N-|S|)(1-c)/N$.  If both pick $u$, use the same neighbour; note that $u\in Z$ implies $u\in S$.  If they
pick different vertices, then $Z$ copies a resident and $S$ copies a mutant.  In every case
$Z\subseteq S$ is kept.
\end{proof}

\subsection{A supermartingale for a region}

The next lemma bounds the number of mutants in a region where a weighted count of
them has a downward drift.  For $h:V\to[0,\infty)$ and $c>0$ put
\begin{equation}\label{eq:Lc}
 (\Lop_ch)(x)=r\sum_{w\sim x}\Bigl(\frac{\lambda c}{d_x}+\frac{\delta}{d_w}\Bigr)h(w)
 -(\lambda c\sigma_x+\delta)\,h(x).
\end{equation}

\begin{lemma}\label{lem:cert}
Let $W\subseteq A\subseteq V$, let $h=0$ outside $A$, let $1/r\le\cl\le\cu\le1$, let
$g$ be a real number, and suppose that $(\Lop_ch)(x)\le-g\,h(x)$ for all $x\in W$ and
$c\in\{\cl,\cu\}$.  Put
\[
 \Phi(S)=\sum_{x\in S}h(x),\qquad
 I(S)=r\sum_{w\in A}h(w)\sum_{x\sim w,\ x\in S\setminus A}
 \Bigl(\frac\lambda{d_x}+\frac\delta{d_w}\Bigr).
\]
If $S\cap A\subseteq W$ and $c(S)\in[\cl,\cu]$, then the drift of $\Phi$ at $S$ is at most
$-g\Phi(S)+I(S)$.  Now let $g>0$, let $\tau$ be the first time at which $S_t\cap A\not\subseteq W$ or
$c(S_t)\notin[\cl,\cu]$, let $I_0\ge0$, and suppose that $I(S_t)\le I_0$ for $t<\tau$.  Then for $n\ge0$ and
$\ell>0$
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\P\bigl(\Phi(S_t)\ge\ell\text{ for some }t\le\min(\tau,n)\bigr)
 \le(\Phi(S_0)+I_0n)/\ell$;
\item $\E[\Phi(S_n);\,n<\tau]\le e^{-gn}\Phi(S_0)+I_0/g$.
\end{enumerate}
Here $\tau$ can be replaced by any earlier stopping time, and then $I(S_t)\le I_0$ is needed only before that time.
At $r=1$ the same holds with the residents in place of the mutants.
\end{lemma}

\begin{proof}
The assumed inequality is linear in $c$, so it holds for all $c\in[\cl,\cu]$.  By
\eqref{eq:rates} the gain of $\Phi$ has rate at most
$\sum_{w\in A\setminus S}h(w)\sum_{x\sim w,\,x\in S}r(\lambda c/d_x+\delta/d_w)$.  A mutant
$x\in A$ turns into a resident at rate
\[
 \sum_{y\sim x,\,y\notin S}\frac{\lambda c}{d_y}+\frac{\delta(d_x-m_x)}{d_x+(r-1)m_x}
 =\lambda c\sigma_x+\delta-\sum_{y\sim x,\,y\in S}
 \Bigl[\frac{\lambda c}{d_y}+\frac{\delta r}{d_x+(r-1)m_x}\Bigr],
\]
and the bracket is at most $r(\lambda c/d_y+\delta/d_x)$.  So the drift is at most
$\sum_{x\in S\cap A}(\Lop_ch)(x)+I(S)$.  Indeed, for neighbours $x,y\in S\cap A$ the
term $r(\lambda c/d_y+\delta/d_x)h(x)$ in the sum of the $(\Lop_ch)(y)$ is not a gain, because $x$ is already
a mutant, but it pays for the reduced loss at $x$.  For $y\in S\setminus A$ the gains and
the reduced losses are what $I(S)$ contains.  This proves the claim on the drift.
For (i), $\Phi(S_{t\wedge\tau})+I_0(n-t\wedge\tau)$, $t\le n$, is a non-negative
supermartingale.  For (ii), $e^{g(t\wedge\tau)}\Phi(S_{t\wedge\tau})-I_0(e^{g(t\wedge\tau)}-1)/g$ is a supermartingale.  Its mean at time $n$
is at most $\Phi(S_0)$, and so $e^{gn}\,\E[\Phi(S_n);n<\tau]\le\Phi(S_0)+I_0(e^{gn}-1)/g$.  The same proof works for an earlier stopping time.
At $r=1$ the two types play the same role.
\end{proof}

\begin{lemma}[finite speed]\label{lem:speed}
Let $\bar\sigma=\max(1,\max_x\sigma_x)$, $U\subseteq V$, $t>0$, and let $m\ge e^2r\bar\sigma t$ be an integer.
The probability that within time $t$ there are updates $x_0\to x_1$, $x_1\to x_2$, \dots,
$x_{m-1}\to x_m$, in this order in time, with $x_0\in U$ is at most $|U|e^{-m}$.  The same
holds for chains of updates with $x_m\in U$.
\end{lemma}

\begin{proof}
The bounds $r(\lambda/d_x+\delta/d_w)$ on the rates of the updates $x\to w$ add up to at most
$r\bar\sigma$, both over $w$ for fixed $x$ and over $x$ for fixed $w$.  So the expected number of
such chains is at most $|U|(r\bar\sigma t)^m/m!\le|U|(er\bar\sigma t/m)^m\le|U|e^{-m}$.
\end{proof}

A vertex is a mutant at time $t$ only if it was one at time $0$ and has not been updated, or if a
chain of updates leads to it from a vertex that was a mutant at time $0$.  So, up to the
probability in the lemma with $U$ the set of initial mutants, no mutant is found at distance $m$ or
more from the initial mutants up to time $t$.  The same is true for residents, with $U$ the set of
initial residents.  In particular, up to the probability in the lemma with $U=\{v\}$, a vertex $v$ whose whole
neighbourhood up to distance $m$ consists of mutants at time $0$ is still a mutant at time $t$.

\subsection{The number \texorpdfstring{$\beta(r)$}{beta(r)}}

For $y>1$ we have
\begin{equation}\label{eq:beta}
 1+y-2r\sqrt y>0\quad\Longleftrightarrow\quad y>\beta(r)=\bigl(r+\sqrt{r^2-1}\bigr)^2 .
\end{equation}
Moreover $r^2\le\beta(r)$, and $\beta(r)$ and $\beta(r)/r$ increase.  If
$0<\lambda<1/2$, then $\beta(r)<\delta/\lambda$ is the same as
$r<\frac12(\sqrt{\delta/\lambda}+\sqrt{\lambda/\delta})=1/(2\sqrt{\lambda\delta})$.
If $1/2<\lambda<1$, then in the same way $\beta(r)<\lambda/\delta$ is the same as
$r<1/(2\sqrt{\lambda\delta})$.
\section{Equal fitness}\label{sec:neutral}

In this section $r=1$, and time is counted in steps.  In one step the line of
Section~\ref{sec:lines} jumps from $y$ to a neighbour $x$ with probability
\[
 P(y,x)=\frac1N\Bigl(\frac\lambda{d_x}+\frac\delta{d_y}\Bigr).
\]

\subsection{The trees}\label{sec:trees}

Let $e=(e_0,e_1,e_2)=(4,3,2)$ if $\lambda>1/2$ and $e=(2,3,4)$ if $\lambda<1/2$.  For $k\ge1$ take
a path $v_{-3k},\dots,v_{3k}$ and add leaves such that $v_i$ has degree
$e_{|i|\bmod3}$.  This is a tree on $12k+5$ vertices if $\lambda>1/2$ and on $12k+3$ vertices if
$\lambda<1/2$ (Figure~\ref{fig:tree}).  For a given $N\ge17$ take
$k=\lf(N-5)/12\rf\ge1$ and hang a path with the missing vertices, at most $13$, on a leaf at
$v_0$ if $\lambda>1/2$ and on the leaf at $v_{3k}$ if $\lambda<1/2$.  This changes no degree on
the path $v_{-3k},\dots,v_{3k}$.  Let $V_-$ and $V_+$ be the components of
the tree without $v_0$ that contain $v_{-1}$ and $v_1$.

On a tree every irreducible Markov chain that can jump along the edges only, in both directions, is reversible.  So for
neighbours $y,x$
\begin{equation}\label{eq:ratio}
 \frac{\pi(x)}{\pi(y)}=\frac{P(y,x)}{P(x,y)}
 =\frac{\lambda d_y+\delta d_x}{\lambda d_x+\delta d_y}.
\end{equation}
On the way out from $v_0$ the degrees run through $e_0,e_1,e_2,e_0,\dots$.  For three degrees
$a,b,c$
\begin{equation}\label{eq:cycle}
\begin{split}
 (\lambda a+\delta b)(\lambda b+\delta c)(\lambda c+\delta a)
 -(\lambda b+\delta a)(\lambda c+\delta b)(\lambda a+\delta c)&\\
 =\lambda\delta(\lambda-\delta)(a-b)(b-c)(a-c)&.
\end{split}
\end{equation}
So every three steps outwards multiply $\pi$ by
\[
 \gamma=\frac{(\lambda e_0+\delta e_1)(\lambda e_1+\delta e_2)(\lambda e_2+\delta e_0)}
 {(\lambda e_1+\delta e_0)(\lambda e_2+\delta e_1)(\lambda e_0+\delta e_2)}
 =1+\frac{\Lambda(1-\Lambda)(2\Lambda-1)}{(4-\Lambda)(3-\Lambda)(1+\Lambda)}>1 .
\]
Hence $\pi(V_-),\pi(V_+)\ge\pi(v_{\pm3k})=\gamma^k\pi(v_0)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.02cm,y=1cm,
  v/.style={circle,fill=black,inner sep=1.5pt},
  l/.style={circle,draw=black,fill=white,inner sep=1.2pt}]
\foreach \i in {-6,...,6} {\node[v] (p\i) at (\i,0) {};}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {-6,...,5} {\draw (p\i)--(p\j);}
\foreach \i in {-3,0,3} {\foreach \d in {-0.22,0.22} {\node[l] (a) at (\i+\d,0.62) {}; \draw (p\i)--(a);}}
\foreach \i in {-6,6} {\foreach \d in {-0.32,0,0.32} {\node[l] (a) at (\i+\d,0.62) {}; \draw (p\i)--(a);}}
\foreach \i in {-4,-1,1,4} {\node[l] (a) at (\i,0.62) {}; \draw (p\i)--(a);}
\foreach \i/\d in {-6/4,-5/2,-4/3,-3/4,-2/2,-1/3,0/4,1/3,2/2,3/4,4/3,5/2,6/4} {\node[font=\small] at (\i,-0.34) {$\d$};}
\node[font=\small] at (0,1.05) {$v_0$};
\node[font=\small] at (-6,1.05) {$v_{-6}$};
\node[font=\small] at (6,1.05) {$v_6$};
\draw[->,thick] (0.6,-0.85)--(5.8,-0.85) node[midway,below,font=\small] {weights grow by $\gamma$ every three steps};
\draw[->,thick] (-0.6,-0.85)--(-5.8,-0.85) node[midway,below,font=\small] {weights grow by $\gamma$ every three steps};
\end{tikzpicture}
\caption{The tree of Theorem~\ref{thm:trees} for $\lambda>1/2$ and $k=2$, with $29$ vertices.  The numbers
are degrees, the open circles are leaves.  Ancestral lines drift outwards on both sides,
so the two ends hardly influence each other.}\label{fig:tree}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:trees}]
Let the mutants start exactly on $V_-$.  If all vertices are residents at time $t$, then a line that
starts at time $t$ at a vertex drawn from $\pi$ conditioned on $V_-$ ends outside $V_-$, so
it has visited $v_0$.  If all vertices are mutants at time $t$, the same holds for a line that starts from $\pi$
conditioned on $V_+$.  By stationarity, for each $s$,
\[
 \P\bigl(X_s=v_{-1},\,X_{s+1}=v_0\mid X_0\in V_-\bigr)
 \le\frac{\pi(v_{-1})P(v_{-1},v_0)}{\pi(V_-)}
 =\frac{\pi(v_0)P(v_0,v_{-1})}{\pi(V_-)}\le\frac{\gamma^{-k}}{2N},
\]
because $NP(v_0,v_{\pm1})=\lambda/3+\delta/e_0\le1/2$.  So each of the two events has
probability at most $t\gamma^{-k}/(2N)$, and $\P(T\le t)\le t\gamma^{-k}/N$.  Summing
$\P(T>t)$ over $0\le t\le N\gamma^k$ gives $\E[T]\ge(N/2)\gamma^k$.

Now start from one mutant at a vertex $u$.  It lies outside one of the sets $V_-$ and $V_+$, say outside $V_+$.  The
mutants take over with probability $\pi(u)$ by \eqref{eq:fpneutral}.  If they have taken over by time $t$, then a line that
starts at time $t$ from $\pi$ conditioned on $V_+$ ends at $u$, so it has visited $v_0$.  So $\P(T>t)\ge\pi(u)-t\gamma^{-k}/(2N)$, and
summing over $0\le t\le2\pi(u)N\gamma^k$ gives $\E[T]\ge\pi(u)^2N\gamma^k$.  For uniform $u$ the mean of
$\E[T]$ is therefore at least $\gamma^k\sum_u\pi(u)^2\ge\gamma^k/N$.
\end{proof}

\subsection{Upper bounds}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
The lower bound for the other $\lambda$ is Theorem~\ref{thm:trees}.  For the upper bounds let $Y_t=\pi(S_t)$, a
martingale.  In a state with both types there is an edge $xy$ with a mutant $x$ and a
resident $y$, and one of the two updates across it happens with probability
\[
 \frac1N\Bigl(\frac\lambda{d_x}+\frac\delta{d_y}+\frac\lambda{d_y}+\frac\delta{d_x}\Bigr)
 =\frac1N\Bigl(\frac1{d_x}+\frac1{d_y}\Bigr)\ge\frac2{N(N-1)} .
\]
With $\pi_{\min}=\min_x\pi(x)$ this gives
\[
 \E\bigl[Y_{t+1}(1-Y_{t+1})\bigr]\le\E\bigl[Y_t(1-Y_t)\bigr]
 -\P(T>t)\,\frac{2\pi_{\min}^2}{N(N-1)} ,
\]
and since $Y_0(1-Y_0)\le1/4$,
\begin{equation}\label{eq:Tpimin}
 \E[T]\le\frac{N(N-1)}{8\,\pi_{\min}^2}.
\end{equation}
For $\lambda=1/2$ the rates $P(y,x)$ are symmetric and $\pi$ is uniform, so
$\E[T]\le N^4/8$.  For $\lambda=1$ the weights $\pi(x)$ are proportional to $1/d_x$, for
$\lambda=0$ to $d_x$, by detailed balance.  In both cases $\pi_{\min}\ge1/(N(N-1))$ and
$\E[T]\le N^6/8$.

Let $\lambda\in(0,1)$ be arbitrary.  Stationarity at $x$ gives, for every neighbour $y$ of
$x$,
\[
 \pi(x)(\lambda\sigma_x+\delta)\ge\pi(y)\Bigl(\frac\lambda{d_x}+\frac\delta{d_y}\Bigr),
\]
and $\sigma_x\le d_x$, so $\pi(x)/\pi(y)\ge\min(1/d_x^2,1/d_y)\ge1/(d_x^2d_y)$.  Take a
shortest path from a vertex with $\pi\ge1/N$ to a given vertex.  Every vertex of the graph is
adjacent to at most three vertices of a shortest path, so the degrees along the path add up to at
most $3N$, and their product is at most $e^{3N/e}$.  Hence $\pi_{\min}\ge N^{-1}e^{-9N/e}$ and
$\E[T]\le(N^4/8)e^{18N/e}$ by \eqref{eq:Tpimin}.
\end{proof}
\section{Fitness close to \texorpdfstring{$1$}{1}}\label{sec:near}

In this section we prove Theorem~\ref{thm:near}.  Time is counted in steps, $r=1+s$ with
$s\ge0$, and $\fp_s=\fp^{1+s}$.  Let $P_s$ be the transition operator of one step, acting on functions of the
state.  For a state $X\subseteq V$ let $z=|X|/N$, let $a_w$ be the share of mutants among the
neighbours of $w$, and let
\begin{equation}\label{eq:Delta}
\begin{split}
 \Delta(X)&=\frac{d}{ds}(P_s\pi)(X)\Big|_{s=0}\\
 &=\frac1N\Bigl\{\lambda\!\!\sum_{\substack{x\in X,\,w\notin X\\x\sim w}}\!\!
 \Bigl[(1-z)\frac{\pi(w)}{d_x}+z\,\frac{\pi(x)}{d_w}\Bigr]
 +\delta\sum_w\pi(w)\,a_w(1-a_w)\Bigr\}.
\end{split}
\end{equation}
For the second line note that the update $x\to w$ has probability
$\frac{\lambda}{d_x}\cdot\frac{1+s\one_{x\in X}}{N(1+sz)}
+\frac\delta{N}\cdot\frac{1+s\one_{x\in X}}{d_w(1+sa_w)}$, that the derivative of this at $s=0$ is
$\frac1N[\lambda(\one_{x\in X}-z)/d_x+\delta(\one_{x\in X}-a_w)/d_w]$, and that the update
changes $\pi(X)$ by $\pi(w)(\one_{x\in X}-\one_{w\in X})$.  Formula \eqref{eq:Delta} shows
that $\Delta(X)\ge0$, that $\Delta(\emptyset)=\Delta(V)=0$, that $\Delta(V\setminus X)=\Delta(X)$, and that
\begin{equation}\label{eq:Deltapos}
 \Delta(X)>0\quad\text{if }\lambda>0\text{ and }\emptyset\ne X\ne V,
\end{equation}
because $G$ is connected.  Put
\[
 \mathcal R(X)=\sum_{t\ge0}(P_0^t\Delta)(X).
\]
The sum converges because the neutral process is absorbed after a time with finite mean and $\Delta=0$ in the
two absorbing states.  So $\mathcal R-P_0\mathcal R=\Delta$ and
$\mathcal R(V\setminus X)=\mathcal R(X)$.  By \eqref{eq:Deltapos}, $\mathcal R(X)\ge\Delta(X)>0$ if $\lambda>0$ and
$\emptyset\ne X\ne V$.

\begin{lemma}[first order]\label{lem:expand}
Let $\bar T\ge1$ be an upper bound for the mean absorption time at $r=1$ from every starting set.
Then $\bigl|\fp_s(X)-\pi(X)-s\,\mathcal R(X)\bigr|\le s^2(1+\bar T)\bar T$ for all $X$ and
$s\ge0$.
\end{lemma}

\begin{proof}
If $h(\emptyset)=h(V)=0$ and $|h-P_0h|\le\eta$ everywhere, then
$|h|\le\eta\bar T$, since $h(X)=\E_X\sum_{t<T}(h-P_0h)(S_t)$ for the neutral process.  The sum
over all updates of the absolute changes of their probabilities between fitness $1$ and $1+s$ is at most $s$, and the sum of the
absolute errors of the linear approximations of these changes is at most $s^2$.  Indeed, for a Bd step the changes add up
to $\frac{2sz(1-z)}{1+sz}$ and the errors to $\frac{2s^2z^2(1-z)}{1+sz}$, and for a dB step at $w$ the same
holds with $a_w$ in place of $z$.  Let $h_1=\fp_s-\pi$.  Since
$P_s\fp_s=\fp_s$ and $P_0\pi=\pi$,
\[
 |h_1-P_0h_1|=|(P_s-P_0)\fp_s|\le s,\qquad\text{so}\qquad|h_1|\le s\bar T .
\]
Let $h_2=\fp_s-\pi-s\mathcal R$.  Then
$h_2-P_0h_2=(P_s-P_0)\fp_s-s\Delta=\bigl[(P_s-P_0)\pi-s\Delta\bigr]+(P_s-P_0)h_1$, which is at most
$s^2+s\cdot s\bar T$ in absolute value.  So $|h_2|\le s^2(1+\bar T)\bar T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}\textup{(b)}]
At $s=0$ the fixation probability $\pi(X)$ increases strictly when a vertex is added.  There are finitely
many sets and $\fp_s(X)$ is continuous in $s$, so this persists for $s$ close to $0$.  Each $\fp_s(X)$ is a
rational function of $s$ without a pole at $0$, its derivative at $s=0$ is $\mathcal R(X)$ by
Lemma~\ref{lem:expand}, and $\mathcal R(X)>0$ for $\emptyset\ne X\ne V$.  So the derivative is positive for $s$
close to $0$, for all these sets at once.
\end{proof}

For part (a) we need a graph on which the neutral process is fast although some vertices have
exponentially small weight.

\begin{lemma}[one peak gives polynomial time]\label{lem:peak}
Let $r=1$, let $v_0\in V$ and $K\ge1$, and suppose that every non-empty set $X\not\ni v_0$ contains a
vertex $x$ which has a neighbour outside $X$ and satisfies $\pi(y)\le K\pi(x)$ for all $y\in X$.  Let
$0<\vartheta\le\min_x\pi(x)$.  Then the mean absorption time is at most
$4N^2(NK+1)^2\log(1+1/\vartheta)$ from every starting set.
\end{lemma}

\begin{proof}
Let $A(X)=\log(1+\pi(X)/\vartheta)$, a number between $0$ and $\log(1+1/\vartheta)$.  The mean of $\pi(X)$ does not change
in a step, and $\log(1+u)\le u$ for $u>-1$, with $\log(1-u)\le-u-u^2/2$ for $0\le u<1$.  So the mean of
$A(X)$ does not grow, and if the vertex $x\in X$ is lost with probability $p$ in the next step, it falls by at
least $\frac p2\bigl(\frac{\pi(x)}{\pi(X)+\vartheta}\bigr)^2$.  Consider $A(X)+A(V\setminus X)$ in a state with both types.  One of the two sets
does not contain $v_0$.  Take $x$ for this set, which we call $X$ again, as in the assumption.  Its neighbour outside takes it
over with probability at least $\frac1N(\frac{\lambda}{N-1}+\frac\delta{N-1})\ge1/N^2$, and
$\pi(X)+\vartheta\le NK\pi(x)+\pi(x)$.  So in every step before absorption the mean of $A(X)+A(V\setminus X)$ falls by at least
$1/(2N^2(NK+1)^2)$.  At the start it is at most $2\log(1+1/\vartheta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}\textup{(a)}]
\emph{The trees.}  Take the trees of Section~\ref{sec:trees} with the two cases exchanged:
$(e_0,e_1,e_2)=(4,3,2)$ if $\lambda<1/2$ and $(2,3,4)$ if $\lambda>1/2$.  By \eqref{eq:cycle} the weights are now
multiplied by $1/\gamma$ in every three steps outwards.  If vertices are missing, hang a path with at most $13$
vertices on a leaf at $v_0$ if $\lambda<1/2$ and on the leaf at $v_1$ if $\lambda>1/2$.  All degrees are at most $4$, so by
\eqref{eq:ratio} the weights of two neighbours differ at most by a factor $4$.  Hence there is a constant $K$ such
that $\pi(y)\le K\pi(x)$ whenever $y$ is at least as far from $v_0$ as $x$.  Let $X\not\ni v_0$ be non-empty and let $x\in X$ have the
smallest distance from $v_0$ in $X$.  The neighbour of $x$ on the way to $v_0$ is not in $X$.  So Lemma~\ref{lem:peak} applies.
We have $k\ge(N-17)/12$, $\pi(v_0)\ge1/(KN)$, and $\pi\ge c\gamma^{-k}/N$ everywhere for some constant $c>0$, so the mean absorption time at $r=1$ is at most $\bar T=CN^5$ with a constant $C\geq1$
that depends only on $\lambda$.

\emph{Two leaves.}  Let $j$ be a leaf at $v_0$ if $\lambda<1/2$ and the leaf at $v_{-1}$ if $\lambda>1/2$, not the one that
carries the additional path.  Then $\pi(j)\ge c/N$ with a constant $c>0$.  Let $i$ be a leaf at $v_{3k}$.  The weights of $i$ and of
$v_{3k}$ are at most $\eta:=K\gamma^{-k}$.

\emph{Adding $i$ to $\{j\}$.}  We compare $\Delta(\{i,j\})$ with $\Delta(\{j\})$.  In \eqref{eq:Delta} the number $z$ grows by
$1/N$.  Everything else that changes carries the weight of $i$ or of its only neighbour $v_{3k}$: the first sum gets the new pair $(i,v_{3k})$,
and in the second only the share $a_{v_{3k}}$ changes.  These changes add up to at most $2\eta/N$ in $\Delta$.  The change of $z$ in the pair formed by $j$ and
its neighbour $y$ contributes $-b/N^2$, where
\[
 b=\lambda\Bigl[\frac{\pi(y)}{d_j}-\frac{\pi(j)}{d_y}\Bigr]
 =\lambda\,\pi(j)\Bigl[\frac{\lambda+\delta d_y}{\lambda d_y+\delta}-\frac1{d_y}\Bigr]
 =\lambda\delta\,\pi(j)\,\frac{d_y^2-1}{d_y(\lambda d_y+\delta)}\ \ge\ \tfrac12\lambda\delta\,\pi(j).
\]
Here we used \eqref{eq:ratio} with $d_j=1$, and $d_y\ge2$.  So
\begin{equation}\label{eq:kappa}
 \Delta(\{j\})-\Delta(\{i,j\})\ \ge\ 3\kappa,\qquad
 3\kappa:=\frac{\lambda\delta\,\pi(j)}{2N^2}-\frac{2\eta}N ,
\end{equation}
and $\kappa\ge c'N^{-3}$ for large $N$, with a constant $c'>0$.  In words: an additional mutant at $i$ is almost worthless for the others, but it raises
the total fitness, and so it lowers the rate at which $j$ gives birth in Bd steps.

\emph{From $\Delta$ to $\mathcal R$.}  Let $\mu$ be the largest value of $|\mathcal R(Y\cup\{v\})-\mathcal R(Y)|$ over all sets $Y$ and all
$v\in\{i,v_{3k}\}$ with $v\notin Y$.  Apply the same neutral update to $\{i,j\}$ and to $\{j\}$.  Afterwards the two sets are equal, or they
differ in $i$ only, or, if the update was $i\to v_{3k}$, they differ in $i$ and $v_{3k}$.  So
$|(P_0\mathcal R)(\{i,j\})-(P_0\mathcal R)(\{j\})|\le2\mu$, and since $\mathcal R-P_0\mathcal R=\Delta$, \eqref{eq:kappa} gives $3\kappa\le\mu+2\mu$.
Hence $\mu\ge\kappa$.  Because $\mathcal R$ takes the same value on a set and on its complement, the difference can be chosen
negative: there are a set $Y$ and a vertex $v\in\{i,v_{3k}\}$, $v\notin Y$, with
$\mathcal R(Y\cup\{v\})\le\mathcal R(Y)-\kappa$.

\emph{Conclusion.}  By Lemma~\ref{lem:expand},
\[
 \fp_s(Y\cup\{v\})-\fp_s(Y)\le\pi(v)-s\kappa+2s^2(1+\bar T)\bar T .
\]
With $s=\kappa/(4(1+\bar T)\bar T)$ the right-hand side is at most $\eta-\kappa^2/(8(1+\bar T)\bar T)$.  The second term is at least of
order $N^{-16}$, while $\eta$ is exponentially small in $N$.  So the difference is negative for all large $N$, and $s\le1/\bar T\to0$.
\end{proof}

The decrease in this proof is tiny.  For a concrete example Lemma~\ref{lem:expand} is too crude, and we use a sharper
bound.

\begin{lemma}[second order]\label{lem:second}
For $w\in V$ let $\omega_w$ be at least as large as every change of $\mathcal R(X)$ that is caused by adding $w$ to a set $X$ or removing it.  For a state $X$, with $z$ and $a_w$ as
in \eqref{eq:Delta}, let
\[
 \mathcal Q(X)=\frac1N\sum_{x\to w}\Bigl(\frac\lambda{d_x}+\frac\delta{d_w}\Bigr)\bigl(\pi(w)+\omega_w\bigr),\qquad
 \mathcal V(X)=\lambda z(1-z)+\frac\delta N\sum_wa_w(1-a_w),
\]
where the first sum is over all updates between neighbours of different type.  Let $B$ and $g$ be upper bounds, for all starting sets, for the means of
$\sum_{t<T}\mathcal Q(S_t)$ and $\sum_{t<T}\mathcal V(S_t)$ in the neutral process.  If $s\ge0$ and $sg<1$, then
\[
 \bigl|\fp_s(X)-\pi(X)-s\,\mathcal R(X)\bigr|\ \le\ \frac{s^2B}{1-sg}\qquad\text{for all }X.
\]
\end{lemma}

\begin{proof}
Let $f=\pi+s\mathcal R$.  An update $x\to w$ has probability $\frac1N(\frac\lambda{d_x}+\frac\delta{d_w})$ at $r=1$.  At $r=1+s$ the two parts of this number are multiplied by
$\frac{1+s\one_{x\in X}}{1+sz}$ and $\frac{1+s\one_{x\in X}}{1+sa_w}$.  These factors differ from $1$ by at most $s$, and from $1+s(\one_{x\in X}-z)$ and $1+s(\one_{x\in X}-a_w)$ by at most $s^2$.
If $x$ and $w$ have different types, then the update changes $\pi(X)$ by $\pm\pi(w)$ and $\mathcal R(X)$ by at most $\omega_w$; otherwise it changes nothing.  Since $P_0\pi=\pi$ and $P_0\mathcal R=\mathcal R-\Delta$, we get
\[
 |P_sf-f|=\bigl|\bigl[(P_s-P_0)\pi-s\Delta\bigr]+s(P_s-P_0)\mathcal R\bigr|\le s^2\mathcal Q .
\]
The functions $f$ and $\fp_s$ agree on $\emptyset$ and on $V$.  So $\fp_s(X)-f(X)$ is the mean of $\sum_{t<T}(P_sf-f)(S_t)$ at fitness $1+s$, started from $X$, and
$|\fp_s-f|\le s^2q_s$, where $q_s(X)$ is the mean of $\sum_{t<T}\mathcal Q(S_t)$ at fitness $1+s$.

It remains to compare $q_s$ with $q_0\le B$.  Let $v_s(X)$ be the mean of $\sum_{t<T}\mathcal V(S_t)$ at fitness $1+s$, so $v_0\le g$.  In a step the parent is drawn from a pool, from all vertices in a Bd step and from the
neighbours of the dying vertex in a dB step.  Given the pool and the type of the parent, the rest of the step does not depend on $s$.  If the pool has the share $z'$ of mutants, then the parent is a mutant with probability
$(1+s)z'/(1+sz')$, which lies between $z'$ and $z'+sz'(1-z')$, and the mean of $z'(1-z')$ in state $X$ is $\mathcal V(X)$.  Hence $(P_s-P_0)h\le sm\mathcal V$ for every function $h$ with values in $[0,m]$.
We have $q_0-P_0q_0=\mathcal Q$, so $q_0-P_sq_0\ge\mathcal Q-sB\mathcal V$, and summing this along the process at fitness $1+s$ we get $q_0\ge q_s-sBv_s$.  In the same way $v_0\ge v_s-sgv_s$.  So
$v_s\le g/(1-sg)$ and $q_s\le B+sBg/(1-sg)=B/(1-sg)$.
\end{proof}

\begin{example}\label{ex:tree}
Let $\lambda=1/7$.  Take a path whose vertices have degrees $2,35,9,4$, repeated $58$ times, and then one of degree $2$, with leaves
added to reach these degrees.  This tree has $2671$ vertices.  Let $S'$ be the set of all $2438$ leaves and $S=S'\setminus\{v\}$, where $v$ is the leaf at the last vertex of the path.
For the neutral process the mean number of steps in which exactly one of two given vertices is a mutant can be computed from linear equations for two ancestral lines that are stopped when they meet.  The function $\mathcal R$ is a linear
combination of such means over all pairs of vertices; the transposed equations express it by the starting set and give numbers $\omega_w$; and $B$ and $g$ can be bounded by the mean meeting times of two lines.  The matrix of these equations has a
non-negative inverse, so approximate solutions with exactly computed residuals give rigorous bounds.  In this way we found
\begin{gather*}
 3.5608<10^{14}\,\pi(v)<3.5609,\qquad -3.5276<10^{5}\bigl(\mathcal R(S')-\mathcal R(S)\bigr)<-3.5275,\\
 B=3409,\qquad g=7.016\cdot10^{6}.
\end{gather*}
By Lemma~\ref{lem:second}, used for $S$ and for $S'$, at $r=1+2\cdot10^{-9}$ the additional mutant changes the fixation probability by a number between $-6.3\cdot10^{-14}$ and $-7.2\cdot10^{-15}$.
\end{example}
\section{Strips}\label{sec:strips}

We now build the graphs for Theorems~\ref{thm:more}, \ref{thm:both} and~\ref{thm:slow}.  Put
\[
 q=\frac\delta\lambda,\qquad Q=\frac\lambda\delta=\frac1q .
\]

\subsection{Layered graphs}\label{sec:layered}

A \emph{pattern} is a list of rational \emph{degrees} $D_0,\dots,D_L>0$ and of rational \emph{up-fractions}
$p_0=1$, $0<p_i<1$ for $0<i<L$, and $p_L=0$.  Put $e_i=1-p_i$.  A graph has this pattern if its vertices
split into layers $V_0,\dots,V_L$ such that, for some number $m_0$, every vertex of $V_i$ has
$m_0p_iD_i$ neighbours in $V_{i+1}$, $m_0e_iD_i$ neighbours in $V_{i-1}$, and no others.  Counting the edges
between two consecutive layers we get, with $n_i=|V_i|$,
\begin{equation}\label{eq:sizes}
 n_ip_iD_i=n_{i+1}e_{i+1}D_{i+1}.
\end{equation}

Every pattern belongs to a connected graph in which, moreover, the edges between any two consecutive
layers form a connected bipartite graph.  To see this, choose $m_0$ such that all numbers $m_0p_iD_i$ and
$m_0e_iD_i$ that are not $0$ are integers and at least $2$, and choose integers $n_i$ that satisfy \eqref{eq:sizes}
and are at least as large as every degree.  Join the $a$-th vertex of $V_i$ to the vertices with the numbers
$af,af+1,\dots,af+f-1$ modulo $n_{i+1}$ of $V_{i+1}$, where $f=m_0p_iD_i$.  Then every vertex of $V_{i+1}$ is
hit $n_if/n_{i+1}$ times, and there are no double edges since $f\le n_{i+1}$.  If this bipartite graph is not
connected, take an edge $xy$ on a cycle in one component and an edge $x'y'$ on a cycle in another; there are cycles
because all degrees are at least $2$.  Replace the two edges by $xy'$ and $x'y$.  The degrees stay the same, no
double edge arises, and the two components become one.  Repeat this.

Let $h$ be a function that depends only on the layer.  In \eqref{eq:Lc} the number $m_0$ cancels, and in layer $i$
\begin{equation}\label{eq:Llayer}
\begin{split}
 (\Lop_ch)_i={}&rp_i\Bigl(\lambda c+\delta\frac{D_i}{D_{i+1}}\Bigr)h_{i+1}
 +re_i\Bigl(\lambda c+\delta\frac{D_i}{D_{i-1}}\Bigr)h_{i-1}\\
 &-\Bigl[\lambda c\Bigl(p_i\frac{D_i}{D_{i+1}}+e_i\frac{D_i}{D_{i-1}}\Bigr)+\delta\Bigr]h_i .
\end{split}
\end{equation}
By \eqref{eq:line}, a line in layer $i$ jumps to layer $i+1$ at rate $p_i(\lambda D_i/D_{i+1}+\delta)$ and to
layer $i-1$ at rate $e_i(\lambda D_i/D_{i-1}+\delta)$.

\subsection{Periods}\label{sec:periods}

A \emph{strip} is a layered graph built from consecutive \emph{periods}, numbered $1,2,\dots$ from the bottom.
Each period has a \emph{type} $o>1$ and a \emph{width factor} $\nu\in\{1,\frac12\}$.  The numbers $e_*$, $\ell$ and
$R$, and if $\lambda>1/2$ also $m$ and $\rho'$, are the same for all periods.  There are two exceptions to the formulas below: in the first layer of the strip
$e=0$ and $p=1$, and in the last one $p=0$ and $e=1$.  The numbers in the neighbouring layers are computed from these values.

\emph{The case $\lambda<1/2$.}  Only types $1<o<q$ are used.  Put $\rho=o/q<1$.  A period has the layers
$j=0,\dots,\ell$ with the degrees $D_j=R^j$.  After layer $\ell$ comes layer $0$ of the next period, again with
degree $1$.
\begin{itemize}
\item $e_0=e_*$;
\item $e_j=p_{j-1}/(\rho R)$ for $1\le j\le\ell-1$;
\item $p_\ell/(1-p_\ell)=\nu e_*\rho^{-(\ell-1)}R^{1-\ell}/p_{\ell-1}$.
\end{itemize}

\emph{The case $\lambda>1/2$.}  Put $\rho=oQ>1$.  A period has the layers $j=0,\dots,\ell$ with the degrees
$R^{mj}$, and then the layers $\ell+1,\dots,\ell+m\ell-1$ with the degrees $R^{m\ell-1},R^{m\ell-2},\dots,R$.  After the
last of them comes layer $0$ of the next period, with degree $1$.
\begin{itemize}
\item $e_0=e_*$;
\item $e_j=p_{j-1}/(\rho R^m)$ for $1\le j\le\ell-1$;
\item $p_\ell/(1-p_\ell)=R^{m-1}/\chi$ with
$\chi=\rho^{\ell-1}p_{\ell-1}\bigl(\rho'/(1-\rho'/R)\bigr)^{m\ell-1}/(\nu e_*)$;
\item $p=\rho'/R$ in the layers $\ell+1,\dots,\ell+m\ell-1$.
\end{itemize}

By \eqref{eq:sizes} the layers $0,\dots,\ell-1$ of a period grow by the factor $\rho$ per layer, and the first layer of
the next period is $\nu$ times as large as the first layer of this one.  (Multiply
$n_{i+1}/n_i=p_iD_i/(e_{i+1}D_{i+1})$ over one period; $p_\ell$ is chosen for this purpose.)  The numbers
$\rho,e_*,R,\rho'$ are taken rational; $o$ may be irrational.  The ratios of the layer sizes inside a period take only finitely many rational values, so
one common denominator serves for all periods.  If $\nu=1$ throughout, then the first
layers of all periods have the same size, so all layer sizes can be bounded independently of the number of
periods.  In a part with $\nu=\frac12$ they double from period to period towards the bottom.

\emph{What the types do.}  Count Bd steps with the weight $c$, and let $R\to\infty$.  In the layers $2,\dots,\ell-1$ the rate at which a line goes up then tends to
$\delta$, and the rate at which it goes down tends to $\lambda c/\rho=\delta c/o$.  So the odds up to down tend to $o/c$.  (In layer $1$ the second limit has the
additional factor $1-e_*$, except in the first period.)  When mutants are rare, $c\approx1$ and the odds are about $o$; when they are common, $c\approx1/r$ and the odds are about $ro$.

\subsection{The Strip Lemma}

Fix $\lambda\in(0,1)$, $\lambda\neq1/2$.  A \emph{scenario} is a triple $(r,[\cl,\cu],O')$ of a fitness $r\ge1$,
numbers $1/r\le\cl\le\cu\le1$ and a finite set $O'$ of types, such that for some $\eps_0>0$
\begin{equation}\label{eq:scenario}
 o\ge(1+\eps_0)\,\cu\,\beta(r)\ \text{ for all }o\in O',\qquad\text{and, if }\lambda>\tfrac12,\quad
 Q\,\cl\ge(1+\eps_0)\,\beta(r).
\end{equation}
Below, $O$ is a finite set of types, contained in $(1,q)$ if $\lambda<1/2$, whose numbers $\rho$ are rational.  The types
that we need later can be chosen anywhere in open intervals, so rationality costs nothing.

\begin{lemma}[Strip Lemma]\label{lem:strip}
Let finitely many scenarios with $O'\subseteq O$ be given, and finitely many pairs $(r,o)$ with $o\in O$, $r>1$ and
$o<\beta(r)$.  There are $\eps'\in(0,1)$ with $r(1-\eps')\ge1$ for these pairs, numbers $g,a>0$, and parameters
$e_*,\ell,R$ \textup{(}and $m,\rho'$\textup{)} such that the following holds for every strip with types in $O$.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em]
\item\label{S1} For each scenario there is a positive function $h$ of the layer with
$(\Lop_ch)_i\le-g\,h_i$ for all $c\in[\cl,\cu]$, in every layer $i$ of every period that has its type in $O'$ and
is not the last period.  From the first layer of a period to the first layer of the next one $h$ grows by a factor
$\theta\ge16$ that depends only on the type and the scenario.  Inside a period $h$ stays within a constant factor of
its value in the first layer.
\item\label{S2} There is a positive function $\zeta$ of the layer that falls from each layer to the next, there by at most a constant
factor, and by a factor of at least $16$ per period, such that at $r=1$ the drift of $\zeta$ along a line is at most $-g\,\zeta$ in every layer outside the last
period.
\item\label{S3} For each pair $(r,o)$ there is a function $\psi$ of the layer, positive on the layers $1,\dots,\ell-1$ of a period
of type $o$ and $0$ on all other layers, such that for all $x$ in the layers $1,\dots,\ell-1$ of this period
\[
 \lambda r(1-\eps')\sum_{u\sim x}\frac{\psi(u)}{d_u}+\frac{\delta r}{d_x}\sum_{u\sim x}\psi(u)
 -(\lambda\sigma_x+\delta)\psi(x)\ \ge\ 2a\,\psi(x).
\]
\end{enumerate}
\end{lemma}

In \ref{S1} the types of the scenario are those in which mutants cannot climb; in \ref{S3} mutants grow within the period.

\begin{proof}
The parameters are chosen in the order $\eps'$, $e_*$, $\ell$, ($\rho'$, $m$), $R$.  ``For large $R$'' is always the last step, and all
limits are for $R\to\infty$ with the other parameters fixed.  In the limit $p_j\to1$ for $1\le j\le\ell-1$, and the finitely many
inequalities that we need take the form below.

\smallskip
\emph{\ref{S1} for $\lambda<1/2$.}  Let $\xi=q/\sqrt{o\,\cu}$ and $\xi_{\mathrm d}=1/(4r^2q)$.  Let $h$ be multiplied by $\xi$ in each
step inside a period of type $o$, and by $\xi_{\mathrm d}$ in the step from layer $\ell$ to the next period.  Note that
$\xi\ge\sqrt q>1$.
\begin{itemize}
\item \emph{Layers $2,\dots,\ell-1$.}  Here
$(\Lop_ch)_j/h_j\to\lambda c(r\xi-1/\rho)+\delta(r/(\rho\xi)-1)$.  At $c=\cu$ this equals
$-(\lambda\cu/\rho)(1+y-2r\sqrt y)$ with $y=o/\cu\ge(1+\eps_0)\beta(r)$, which is negative by \eqref{eq:beta}.  It does not
decrease in $c$, because $r\xi\rho=r\sqrt{o/\cu}\ge1$.  So it is negative on $[\cl,\cu]$.
\item \emph{Layer $1$.}  The same with $1/\rho$ replaced by $(1-e_*)/\rho$; in the first period there is no change.  This adds
$-(e_*/\rho)(r\delta/\xi-\lambda c)\le0$, because $r\delta/\xi=r\lambda\sqrt{o\,\cu}\ge\lambda c$.
\item \emph{Layer $0$.}  The limit is $(1-e_*)r\lambda c\xi+re_*\lambda c/\xi_{\mathrm d}-\delta$, without the terms with $e_*$ in
the first period.  Here $r\lambda c\xi\le r\delta\sqrt{\cu/o}\le\delta/\sqrt{1+\eps_0}$, since
$o/\cu\ge(1+\eps_0)r^2$, and $re_*\lambda c/\xi_{\mathrm d}\le4r^3\delta e_*$.  For
$e_*\le(1-1/\sqrt{1+\eps_0})/(8r^3)$ the limit is at most $-(\delta/2)(1-1/\sqrt{1+\eps_0})$.
\item \emph{Layer $\ell$.}  Put $\Pi=p_\ell R^\ell$.  By \eqref{eq:Llayer},
$(\Lop_ch)_\ell/h_\ell\le r\Pi(\lambda/R^\ell+\delta)\xi_{\mathrm d}+r(\lambda+\delta R)/\xi-\lambda c\Pi$.  The first term
is at most $2r\delta\Pi\xi_{\mathrm d}=\lambda\Pi/(2r)$ for large $R$.  The second is at most $rR$, which is at most $\lambda\Pi/(4r)$ if
$\Pi\ge4r^2R/\lambda$.  The third is at most $-\lambda\Pi/r$.  The sum is at most $-\lambda\Pi/(4r)$.  As for the
condition on $\Pi$: for large $R$ we have $p_\ell\le1/2$, so $\Pi\ge\frac12\nu e_*\rho^{-(\ell-1)}R\ge4r^2R/\lambda$ as soon as
$\rho^{-(\ell-1)}\ge16r^2/(\lambda e_*)$.  This holds for large $\ell$ because $\rho<1$.
\item $\theta=\xi^\ell\xi_{\mathrm d}\ge q^{\ell/2}/(4r^2q)\ge16$ for large $\ell$.
\end{itemize}

\smallskip
\emph{\ref{S1} for $\lambda>1/2$.}  Let $\xi=q/\sqrt{o\,\cu}$ in the steps between the layers $0,\dots,\ell$, and
$\xi'=\sqrt{Q\,\cl}$ in all later steps of the period, including the step to the next period.  By \eqref{eq:scenario},
$\xi'\ge r\sqrt{1+\eps_0}$.
\begin{itemize}
\item \emph{Layers $1,\dots,\ell-1$.}  As before, with $R^m$ in place of $R$.
\item \emph{Layer $0$.}  The limit is $(1-e_*)r\lambda c\xi+re_*\lambda c/\xi'-\delta\le\delta/\sqrt{1+\eps_0}+e_*\lambda-\delta
\le-(\delta/2)(1-1/\sqrt{1+\eps_0})$ for $e_*\le(q/2)(1-1/\sqrt{1+\eps_0})$.
\item \emph{Layers $\ell+1,\dots$}  The limit is $r\delta\rho'\xi'+r\lambda c/\xi'-\lambda c\rho'-\delta$.  For $\rho'=1$ it
equals $\delta(r\xi'+rQc/\xi'-Qc-1)$.  This does not increase in $c$ because $\xi'\ge r$, and at $c=\cl$ it equals
$-\delta(1+y-2r\sqrt y)$ with $y=Q\,\cl\ge(1+\eps_0)\beta(r)$, which is negative.  Lowering $\rho'$ from $1$ adds
$(1-\rho')(\lambda c-r\delta\xi')\le(1-\rho')\lambda$.  So the limit is negative for $\rho'<1$ close to $1$.
\item \emph{Layer $\ell$.}  As $R\to\infty$, $\chi$ tends to $\chi_\infty=\rho^{\ell-1}(\rho')^{m\ell-1}/(\nu e_*)$, which is as small as we like for large $m$.  Since
$e_\ell R^m=p_\ell\chi R$ and $p_\ell\to1$, we have $(\Lop_ch)_\ell/(Rh_\ell)\to r\delta\xi'+r\delta\chi_\infty/\xi-\lambda c(1+\chi_\infty)\le\delta\xi'(r-\xi')+r\delta\chi_\infty/\xi$, because
$\lambda c\ge\lambda\cl=\delta\xi'^2$.  This is negative if $\chi_\infty<\xi\xi'(\xi'-r)/r$.
\item $\theta=\xi^\ell(\xi')^{m\ell}\ge16$ for large $m$, because $\xi'>1$.
\end{itemize}

\smallskip
\emph{\ref{S2}.}  Let $\zeta$ be multiplied by $1/\sqrt o$ in the steps between the layers $0,\dots,\ell$ of a period of type $o$.  In
the step from layer $\ell$ to the next period let it be multiplied by $1/4$ if $\lambda<1/2$; if $\lambda>1/2$ let it be multiplied by
$1/\sqrt Q$ in all later steps.  We divide the drift by $\zeta$.
\begin{itemize}
\item \emph{Layers $1,\dots,\ell-1$:} up at rate $\delta$, down at rate $\lambda/\rho=\delta/o$, in layer $1$ at $(1-e_*)$ times this rate, except in the first period.  The limit is
at most $\delta(1/\sqrt o-1)+(\delta/o)(\sqrt o-1)=-\delta(1-1/\sqrt o)^2$.
\item \emph{Layer $0$:} up at rate $(1-e_*)\delta$, down at rate $e_*\delta$.  The limit is at most
$(1-e_*)\delta(1/\sqrt o-1)+e_*\delta\max(3,\sqrt Q-1)<0$ for small $e_*$.
\item \emph{Layer $\ell$ for $\lambda<1/2$:} up at rate at least $\lambda\Pi$, down at rate at most $\lambda R+\delta\le R$.  This gives at
most $-\frac34\lambda\Pi+R\sqrt q<0$, because $\Pi\ge2\sqrt q\,R/\lambda$ also holds for large $\ell$.  \emph{For
$\lambda>1/2$:} divided by $R$ the limit is $\lambda(1/\sqrt Q-1)+\lambda\chi_\infty(\sqrt o-1)<0$ for large $m$.
\item \emph{Layers $\ell+1,\dots$ \textup{(}$\lambda>1/2$\textup{)}:} up at rate $\lambda\rho'$, down at rate $\delta$.  The limit is
$\lambda\rho'(1/\sqrt Q-1)+\delta(\sqrt Q-1)=\delta(\sqrt Q-1)(1-\rho'\sqrt Q)<0$ for $\rho'$ close to $1$.
\end{itemize}
Per period $\zeta$ falls by the factor $4\,o^{\ell/2}$ or $o^{\ell/2}Q^{m\ell/2}$, which is at least $16$ for large $\ell$ or $m$.

\smallskip
\emph{\ref{S3}.}  In the limit the left-hand side in layer $j$ is
$\lambda r(1-\eps')\psi_{j-1}/\rho+\delta r\psi_{j+1}-(\lambda/\rho+\delta)\psi_j$; in layer $1$, where $\psi_0=0$, the loss is only
smaller.  Take $\psi_j=\mu^j\sin(\pi j/\ell)$ with $\mu^2=\lambda(1-\eps')/(\rho\delta)$.  Then the first two terms add up to
$2r\sqrt{\lambda\delta(1-\eps')/\rho}\,\cos(\pi/\ell)\,\psi_j$.  Since $\lambda/\rho=\delta/o$, the left-hand side is at least
$(\delta/o)\bigl[2r\sqrt{o(1-\eps')}\cos(\pi/\ell)-1-o\bigr]\psi_j$, and $2r\sqrt o>1+o$ because $1<o<\beta(r)$.  So it is positive for
small $\eps'$ and large $\ell$.
\end{proof}

\subsection{Copies and the bridge}\label{sec:copies}

For a graph $\Gamma$ and $M\ge1$ let $\Gamma[M]$ be the graph in which every vertex of $\Gamma$ is replaced by $M$
\emph{copies}; copies of adjacent vertices are adjacent, and copies of the same vertex are not.  All degrees are multiplied by $M$.
The $M$ copies of a vertex of $\Gamma$ form a \emph{class}.  If $\Gamma$ is a strip, then $\Gamma[M]$ is a strip with the same
pattern, with $Mm_0$ in place of $m_0$.

The graphs below are either $\Gamma[M]$ for one strip $\Gamma$, or they consist of $A[M]$ and $B[M]$ for two strips $A$ and $B$ and one additional edge, the
\emph{bridge} $x_0y_0$, between a vertex $x_0$ in the bottom layer of $A[M]$ and a vertex $y_0$ in the bottom layer of $B[M]$.  In the
second case we also write $A$ and $B$ for the two parts of the graph.  The bridge raises two degrees by $1$, a relative change of at most $1/M$.  So for
the functions $h$ and $\zeta$ of Lemma~\ref{lem:strip}, defined on one part and $0$ on the other, it changes
$(\Lop_ch)(x)/h(x)$ and the relative drift of $\zeta$, without the jump across the bridge, by $O(1/M)$.  For $M\ge M_0$
the inequalities in \ref{S1} and \ref{S2} therefore hold in each part with $g/2$ in place of $g$, and we call this number $g$ again.  If we apply
Lemma~\ref{lem:cert} with one of the parts as the set $A$, then $I(S)\le r\cdot h(\text{bottom layer})\cdot2/M$, because all degrees are at least $M$.

\emph{Constants.}  $C$ and $c_0$ denote positive constants, large and small, that depend on $\lambda$, the fitness values, $\eps$ and the parameters
of the strips, but not on the number of periods or on $M$.  They may change from line to line.  The function $h$ is normalised to be $1$ on the
first layer of period $1$, and $h_i$ is its value on the first layer of period $i$.  So $h_{i+1}/h_i\in[16,C]$, and $h$ lies between $c_0h_i$ and
$Ch_i$ on period $i$.  In the same way $\zeta=1$ on the first layer of the strip, and $\zeta\le16^{-(i-1)}$ on period $i$.  The layer sizes of $\Gamma$ are chosen such that the
top period of each part has at most $C$ classes.  So a period in a stretch with $\nu=1$ that reaches up to the top has at least $M$ and at most $CM$
vertices, and a part with $n$ periods has at most $CM2^n$ vertices.
\section{Slow absorption under selection}\label{sec:slow}

\begin{proof}[Proof of Theorem~\ref{thm:slow}]
\emph{The case $\lambda<1/2$.}  We have $1\le\beta(r)/r<q$, so there is a type $o>1$ with $\beta(r)/r<o<q$.  Choose
$\cu>1/r$, or $\cu=1$ if $r=1$, and $\eps_0>0$ with $o\ge(1+\eps_0)\,\cu\,\beta(r)$.  Apply Lemma~\ref{lem:strip} with $O=\{o\}$ and the
scenarios $(r,[1/r,\cu],\{o\})$ and $(1,\{1\},\{o\})$.  Let $A$ be a strip of $J_0K$ periods and $B$ a strip of $K$ periods, all of type $o$ and with
$\nu=1$.  Take a constant $M\ge M_0$, and join the two bottoms by a bridge as in Section~\ref{sec:copies}.  The constants $J_0$ and $\eta>0$
are chosen below.  The mutants start on $S_0=A$.

\emph{Residents in $A$.}  By Lemma~\ref{lem:compare} we can run a neutral process $Z$ with $Z_0=A$ and $Z_t\subseteq S_t$.  Let $\tau_A$ be
the first time at which $A\setminus Z_t$ contains a vertex of a period $\ge\eta J_0K$ of $A$.  We apply Lemma~\ref{lem:cert}(i) at
$r=1$ to the residents of $Z$ in $A$, with $h$ from the second scenario.  At time $0$ we have $\Phi=0$, and $I_0\le C$.  So
$\P(\tau_A\le t)\le Ct\,16^{-\eta J_0K+2}$.  Before $\tau_A$ at most $C\eta J_0K$ vertices of $A$ and at most $CK$ of $B$ are residents, and
$N\ge J_0K$.  So the share $u$ of the residents is at most $C(\eta+1/J_0)$, and $c(S_t)=1/(r-(r-1)u)\le\cu$ if $J_0$ and $1/\eta$ are
large enough.  For $r=1$ there is nothing to check here.

\emph{Mutants in $B$.}  Before $\tau_A$ we can apply Lemma~\ref{lem:cert}(i) to the mutants in $B$ with $h$ from the first scenario, $\Phi(S_0)=0$ and
$I_0\le C$, as long as the last period of $B$ contains no mutant.  So a mutant reaches the last period of $B$ before the time
$\min(\tau_A,t)$ with probability at most $Ct\,16^{-K+2}$.

\emph{Conclusion.}  We have $N\le CK$.  Let $t=e^{2\alpha N}$ with $\alpha$ small.  Except with probability $\frac12e^{-\alpha N}$ neither of the two events
happens before time $t$.  Then up to time $t$ the last period of $A$ contains only mutants and the last period of $B$ only residents,
and the process is not absorbed.  The number of steps before time $t$ is at least $e^{\alpha N}$, except with probability $e^{-c_0N}$.

\smallskip
\emph{The case $\lambda>1/2$.}  Now $\beta(r)<Q$.  Take a type $o>\beta(r)$ and $\cl\in[1/r,1)$, or $\cl=1$ if $r=1$, and $\eps_0>0$ with
$Q\,\cl\ge(1+\eps_0)\beta(r)$ and $o\ge(1+\eps_0)\beta(r)$, and the scenarios $(r,[\cl,1],\{o\})$ and $(1,\{1\},\{o\})$.  Use the same graph, but start
with $S_0=B$.  Mutants enter $A$ over the bridge.  By Lemma~\ref{lem:cert}(i) with the first scenario they do not reach a period $\ge\eta J_0K$ of $A$ before
time $t$, except with probability $Ct\,16^{-\eta J_0K+2}$, as long as $c(S_t)\ge\cl$.  As long as they have not reached it, at most $C(\eta J_0K+K)$ vertices are mutants,
so $c(S_t)\ge\cl$ if $J_0$ and $1/\eta$ are large enough.  The residents of the neutral comparison process do not reach the last period of $B$ before
time $t$, except with probability $Ct\,16^{-K+2}$.  The conclusion is the same.
\end{proof}

The degrees are bounded in $K$ because $M$ and the pattern are fixed, and the number of vertices grows by a bounded amount when $K$ grows by $1$.
\section{Mutants fill a region}\label{sec:density}

In this section $G$ is $\Gamma[M]$ for a strip $\Gamma$, or it consists of $A[M]$, $B[M]$ and a bridge as in Section~\ref{sec:copies}.  In the second case let $\Gamma$ be the disjoint union of the
two strips $A$ and $B$ before they are copied and joined.  So $|\Gamma|$ is the number of classes.
For a class $v$ let $z_v(t)$ be the share of mutants among its $M$ copies.  The neighbours $u\sim v$ and the degrees $d_v$ are those in $\Gamma$.
Fix $r>1$ and $\eps'$ with $r(1-\eps')\ge1$, let $\varphi_r(x)=rx/(1+(r-1)x)$ and $\bar z_v=\frac1{d_v}\sum_{u\sim v}z_u$, and put
\begin{equation}\label{eq:bv}
 b_v(z)=\lambda r(1-\eps')(1-z_v)\sum_{u\sim v}\frac{z_u}{d_u}-\lambda z_v\sum_{u\sim v}\frac{1-z_u}{d_u}
 +\delta\bigl(\varphi_r(\bar z_v)-z_v\bigr).
\end{equation}
By \eqref{eq:rates} the share $z_v$ has the drift
$\lambda rc(1-z_v)\sum_uz_u/d_u-\lambda cz_v\sum_u(1-z_u)/d_u+\delta(\varphi_r(\bar z_v)-z_v)$, up to an error $C/M$ at the bridge.  While
$c(S)\ge1-\eps'$, this is at least $b_v(z)-C/M$.  On $[0,1]^\Gamma$ we have $\partial b_v/\partial z_u\ge0$ for $u\ne v$ and
$\partial b_v/\partial z_v\le0$, and all row sums of $|\partial b/\partial z|$ are at most a constant $C_1\ge1$.  The flow $y'=b(y)$ keeps
$[0,1]^\Gamma$.  Because of the signs, a function with $y'\le b(y)$, a \emph{sub-solution}, stays below every solution that starts above it.
The probabilities in the next lemmas are conditional on the history up to the time at which the interval in question begins.

\begin{lemma}[law of large numbers]\label{lem:lln}
For all $\eta,t>0$ there are $c_1>0$ and $M_1$ such that for $M\ge M_1$ the following holds except with probability $2|\Gamma|e^{-c_1M}$.
If $y$ solves $y'=b(y)$ and $0\le y(0)\le z(0)$, then $z_v(s)\ge y_v(s)-\eta$ for all classes $v$ and all $s\le t$ such that $c(S)\ge1-\eps'$ on $[0,s]$.
\end{lemma}

\begin{proof}
Let $\mathcal M_v$ be the martingale part of $z_v$.  It has jumps of size $1/M$ at total rate at most $CM$.  For $\vartheta>0$ the processes
$\exp\bigl(\pm\vartheta M\mathcal M_v(s)-sCM(e^\vartheta-1-\vartheta)\bigr)$ are supermartingales, so
$\P(\sup_{s\le t}|\mathcal M_v(s)|>\eta_0)\le2\exp\bigl(-M(\vartheta\eta_0-tC(e^\vartheta-1-\vartheta))\bigr)\le2e^{-c_1M}$ for small $\vartheta$.  Suppose that
$|\mathcal M_v|\le\eta_0$ for all $v$, and put $E_v=y_v-z_v+\mathcal M_v$.  By the mean value theorem
$b_v(y)-b_v(z)=\sum_{u\ne v}g_{vu}(y_u-z_u)-g_{vv}(y_v-z_v)$ with $g_{vu}\ge0$ for all $u$ and $\sum_ug_{vu}\le C_1$.  So
$E_v'\le\sum_{u\ne v}g_{vu}E_u-g_{vv}E_v+C_1\eta_0+C/M$ and $E_v(0)\le0$.  The maximum $\Psi$ of the $E_v$ and $0$ therefore satisfies
$\Psi'\le C_1\Psi+C_1\eta_0+C/M$ at almost every time, and $y_v-z_v\le\Psi+\eta_0\le(2\eta_0+C/M)e^{C_1t}+\eta_0$.  Choose $\eta_0$ small and $M_1$ large.
\end{proof}

\begin{lemma}[growth]\label{lem:growth}
Let $(r,o)$ be one of the pairs in \ref{S3}.  There are $\kappa\in(0,1/2)$, $t_0,c_1>0$ and $M_1$ such that for $M\ge M_1$ the following holds.  Suppose that at time $t$ every
class of a period $j$ of type $o$ with $\nu=1$ has $z\ge\kappa$.  Then the probability that $c(S)\ge1-\eps'$ on the whole interval $[t,t+t_0]$, and that nevertheless at time $t+t_0$ some class
of one of those periods among $j-1,j,j+1$ that have type $o$ and $\nu=1$ has $z<\kappa$, is at most $2|\Gamma|e^{-c_1M}$.
\end{lemma}

\begin{proof}
Let $y$ solve $y'=b(y)$, starting from $\kappa$ on period $j$ and from $0$ elsewhere.

(1) Since $\varphi_r(x)\ge x$, we have $y_v'=b_v(y)\ge\delta\bar y_v-Cy_v$.  So if a path of $n$ steps leads from the class $v$ to the class $u$, then
$y_v(s+1)\ge e^{-C}\frac{1}{n!}(\delta/d_{\max})^n\,y_u(s)$, where $d_{\max}$ is the largest degree in $\Gamma$.  Every class outside the last layer has neighbours in the next layer, and every class outside the first layer has
neighbours in the previous one.  So from every class of the periods $j-1,j,j+1$ one can walk in one direction, in a bounded number of steps, to some class of any given layer of these periods.  Hence there is
$c_2\in(0,1]$, independent of the number of periods, such that
\[
 y_v(s+1)\ \ge\ c_2\min_uy_u(s)\qquad\text{for all $s$ and all classes $v$ of the periods $j-1,j,j+1$,}
\]
where $u$ runs through the classes of an arbitrary fixed layer of these periods.

(2) Let $\psi$ be the function of \ref{S3} in a period of type $o$, scaled to have maximum $1$.  For small $\kappa_1$ and $0\le\kappa'\le\kappa_1$ we have
$b(\kappa'\psi)\ge a\kappa'\psi$.  Indeed, where $\psi>0$, $b_v(\kappa'\psi)$ is $\kappa'$ times the left-hand side of the inequality in \ref{S3} minus
$\lambda(r(1-\eps')-1)\kappa'^2\psi_v\sum_u\psi_u/d_u$ minus $\delta(rx-\varphi_r(x))$ with $x=\kappa'\bar\psi_v$, and $rx-\varphi_r(x)\le r^2x^2$.  So it is at least
$\kappa'(2a\psi_v-C\kappa')$, and $\psi_v$ is bounded from below there.  Where $\psi=0$, $b_v(\kappa'\psi)\ge0$.

(3) So, once $y\ge\kappa'\psi$, the solution $y$ grows at least like $\min(\kappa_1,\kappa'e^{as})\psi$.  Put $\kappa=c_2\kappa_1/2$ and
$t_0=2+a^{-1}\log(\kappa_1/(c_2\kappa))$.  By (1), used with a layer of period $j$, $y\ge c_2\kappa\psi$ at time $1$ in each of the three periods that has type $o$ and $\nu=1$.  At time
$t_0-1$ we have $y\ge\kappa_1\psi$ there.  Using (1) with a layer of such a period in which $\psi=1$, we get $y\ge c_2\kappa_1=2\kappa$ at time $t_0$ in every class of this period.
Lemma~\ref{lem:lln} with $\eta=\kappa$ finishes the proof.
\end{proof}

\begin{lemma}[the top fills up]\label{lem:top}
For all $\kappa\in(0,1]$, $\eta>0$ and $w_0$ there are $W_1,t_1,c_1,M_1$ such that for $M\ge M_1$ the following holds.  Suppose that at time $t$ every class in the top $W_1$ periods of one of the strips
has $z\ge\kappa$.  Then the probability that $c(S)\ge1-\eps'$ on the whole interval $[t,t+t_1]$, and that nevertheless at time $t+t_1$ some class in the top $w_0$ periods of this strip has $z<1-\eta$, is at most
$2|\Gamma|e^{-c_1M}$.
\end{lemma}

\begin{proof}
For a constant vector $u\in[0,1]$,
$b_v(u)=u(1-u)\bigl[\lambda(r(1-\eps')-1)\sigma_v+\delta(r-1)/(1+(r-1)u)\bigr]\ge u(1-u)\,\delta(r-1)/r$.  So the solution $\bar y$ that starts from
$\kappa$ everywhere is at least $1-\eta/3$ at a suitable time $t_1$.  Let $y$ start from $\kappa$ on the top $W_1$ periods and from $0$ elsewhere.  The difference
$\bar y-y\ge0$ satisfies $(\bar y-y)_v'\le\sum_{u\sim v}g_{vu}(\bar y-y)_u$ with row sums at most $C_1$; at time $0$ it is at most $1$, and $0$ on the top $W_1$ periods.
So $(\bar y-y)_v(t_1)\le\sum_{i\ge n}(C_1t_1)^i/i!$, where $n$ is the distance from $v$ to the periods below the top $W_1$.  This is at most $\eta/3$ on the top $w_0$ periods if $W_1$ is
large.  Use Lemma~\ref{lem:lln} with $\eta/3$.
\end{proof}

\begin{lemma}[where $\pi$ sits]\label{lem:pi}
On $\Gamma[M]$ for one strip $\Gamma$, the top $w_0$ periods have $\pi$-weight at least $1-C16^{-w_0}$.  On a graph with a bridge, where $A$ has $n_A$ periods and $B$ has
$n_B>w_0$ periods, the top $w_0$ periods of $B$ have $\pi$-weight at least $1-C16^{-w_0}-C^{n_A+1}16^{-n_B}$.  In both cases vertices of the same layer have the
same $\pi$-weight, except $x_0$ and $y_0$.
\end{lemma}

\begin{proof}
For neighbours $y,x$ with degrees $d,e$ detailed balance of the line reads $\pi(x)/\pi(y)=\mathcal D(d,e):=(\lambda d+\delta e)/(\lambda e+\delta d)$.  This number lies between $q$ and
$Q$, and $\mathcal D(d,e)\mathcal D(e,d)=1$.

\emph{One strip.}  The ratios depend only on the two layers, so a function of the layer satisfies detailed balance on every edge, and this function is $\pi$.  By \ref{S2} the drift of $\zeta$ along the
line is at most $-g\zeta$ below the last period, and at most $C\zeta_{\mathrm{top}}$ in the last period, where $\zeta_{\mathrm{top}}$ is the value of $\zeta$ on the first layer of the last
period; here we use that $\zeta$ falls by at most a constant factor in the step into the last period.  The mean of the drift under $\pi$ is $0$, so $g\sum\pi(x)\zeta(x)\le C\zeta_{\mathrm{top}}$, with the sum over all $x$ below the last period.  On the $i$-th period from the top $\zeta$ is at least $c_016^{i-1}\zeta_{\mathrm{top}}$.

\emph{Bridge.}  On $B$ take the weights of the strip $B[M]$ without the bridge and change only the weight of $y_0$.  All other neighbours of $y_0$ lie in one layer.  If they have degree $e$ and
$y_0$ had degree $d$ before the bridge was added, multiply its weight by $\mathcal D(d,e)/\mathcal D(d+1,e)$.  Do the same on $A$ for $x_0$.  Then scale one of the two sides such that detailed balance holds on the
bridge.  Now it holds on every edge, so these weights are proportional to $\pi$.  The two correction factors and all ratios across edges lie between $1/C$ and $C$.  By the result for one strip, the part of $B$ below its top $w_0$ periods has weight at most $C16^{-w_0}\pi(B)$, and the bottom layer of $B$ has weight at most
$C16^{-n_B}$.  This layer has at least $M$ vertices of equal weight, up to the factor at $y_0$, so $\pi(y_0)\le(C/M)16^{-n_B}$.  Then $\pi(x_0)\le C\pi(y_0)$, and every vertex of $A$ has
weight at most $C^{n_A}\pi(x_0)$, because it is at most $Cn_A$ layers away from the bottom of $A$.  Since $A$ has at most $CM2^{n_A}$ vertices, $\pi(A)\le C^{n_A+1}16^{-n_B}$ with a larger $C$.
\end{proof}

\begin{lemma}[takeover]\label{lem:takeover}
Let $\eps>0$ and let $(r,o)$ be one of the pairs in \ref{S3}.  Let $\kappa$ and $t_0$ be as in Lemma~\ref{lem:growth}, let $w_0\ge1$, and let $W_1\ge w_0$ and $t_1$ be as in
Lemma~\ref{lem:top} with this $\kappa$ and $\eta=\eps$.  Let the top $K\ge W_1$ periods of a strip \textup{(}of one of the parts, if there is a bridge\textup{)} have type $o$ and $\nu=1$, and let the ends
of the bridge, if there is one, lie outside them.  There are $c_1>0$ and $M_1$, independent of $K$, such that for $M\ge M_1$ the following holds.  Suppose that at time $t$ one of these $K$ periods consists of mutants only.  Given the history up to $t$, the probability that
$c(S)\ge1-\eps'$ holds on the whole interval $[t,t+(K+1)t_0+t_1]$ and that nevertheless some class in the top $w_0$ periods has $z<1-\eps$ at its end is at most $CK|\Gamma|e^{-c_1M}$.
From every state in which every class in the top $w_0$ periods has $z\ge1-\eps$, the mutants take over with probability at least $(1-\eps)\,\pi(\text{top $w_0$ periods})$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:growth} $K+1$ times, with the smaller $c_1$ and the larger $M_1$ of Lemmas~\ref{lem:growth} and~\ref{lem:top}: after $i$ rounds those of the $K$ periods that are at distance at most $i$ from the first one have $z\ge\kappa$.  In each round one solution of $y'=b(y)$ is
enough: start it at $\kappa$ on all periods covered so far and at $0$ elsewhere.  It dominates the solutions that start from the single periods, so one use of Lemma~\ref{lem:lln} shows that the covered periods keep
$z\ge\kappa$ and that their neighbours reach it.  Then use Lemma~\ref{lem:top}.  The last statement follows from Lemma~\ref{lem:compare}, because $\pi$ is constant on each class in the top $w_0$ periods, so $\fp^r(S)\ge\pi(S)\ge(1-\eps)\pi(\text{top $w_0$ periods})$.
\end{proof}
\section{More mutants can lose}\label{sec:more}

\begin{proof}[Proof of Theorem~\ref{thm:more}]
We prove the theorem with $3\eps$ in place of $\eps$.  Choose a type $\oG>\beta(r)$ for the guard.  If $\lambda<1/2$ we also need $\oG<q$, which is possible because $\beta(r)<q$ by \eqref{eq:admissible}.  Choose a type $\oC$ for the core with
$\max(1,\beta(r)/r)<\oC<\beta(r)$, and $\cu>1/r$ with $\oC>\cu\,\beta(r)$.  Apply Lemma~\ref{lem:strip} with $O=\{\oG,\oC\}$, the pair $(r,\oC)$ and the scenarios
\begin{itemize}
\item I: $(r,[1/r,\cu],\{\oG,\oC\})$,
\item II: $(r,[1/r,1],\{\oG\})$.
\end{itemize}
For $\lambda>1/2$ both need $Q/r>\beta(r)$, which is \eqref{eq:admissible}.  So in the core the mutants tend to grow in number while they are rare in the whole population, by \ref{S3}, but their weighted number has a downward drift once $c(S)\le\cu$, by \ref{S1} for
scenario I.  In the guard it has a downward drift for every value of $c(S)$, so there they climb far only with very small probability.

\emph{The graph.}  Take $\Gamma[M]$ for one strip $\Gamma$ with $\nu=1$: periods $1,\dots,H$ of type $\oG$, the \emph{guard}, and periods $H+1,\dots,H+K$ of type $\oC$, the \emph{core}.  Let
$H=C_HK$ with a large constant $C_H$, let $M=K$, and let $K\to\infty$.  So $N$ lies between $K(H+K)$ and $CK(H+K)$.

\emph{The sets.}  $S$ is period $j_*=H+\lc K/2\rc$, all of its vertices, and $S'$ consists of the periods $1,\dots,j_*$.

\smallskip
(a) \emph{$\fp^r(S)\ge1-3\eps$ for large $K$.}  Let $t_a=(K+1)t_0+t_1$ as in Lemma~\ref{lem:takeover}.  By Lemma~\ref{lem:speed}, except with probability $|S|e^{-c_0K}$, no mutant gets more than $C_1K$ periods below the core up to time $t_a$.  So up to time $t_a$ at most the share $C(1+C_1)K/H$ of all
vertices are mutants, and $c(S_t)\ge1-\eps'$ if $C_H$ is large.  Lemmas~\ref{lem:takeover} and~\ref{lem:pi} give $\fp^r(S)\ge(1-\eps)(1-C16^{-w_0})-o(1)\ge1-3\eps$ for $w_0$ large and then $K$
large.

\smallskip
(b) \emph{$\fp^r(S')\to0$.}  At the start only the upper half of the core is resident.  Let $t_b=c_aH$ with a constant $c_a>0$.  By Lemma~\ref{lem:speed}, except with probability $CMKe^{-c_0H}$, the residents stay within
$CHc_a$ periods below the core up to time $t_b$.  So their share is at most $C(K/H+c_a)$, and $c(S_t)\le\cu$ for $t\le t_b$ if $c_a$ is small and $C_H$ large.  Fix $c_a$.

Use the function $h$ of scenario I, and let $\tau$ be the first time at which a mutant is in the last period or $c(S_t)>\cu$.  On $S'$ the values of $h$ add up to at most $CMh_{j_*}$.  By
Lemma~\ref{lem:cert}(i), with $A=V$ and so $I=0$, and by the bound on $c(S_t)$,
\[
 \P(\tau\le t_b)\le CMKe^{-c_0H}+\frac{CMh_{j_*}}{h_{H+K}}\le CK^2e^{-c_0H}+CK\,16^{-K/2+1}\to0 .
\]
By Lemma~\ref{lem:cert}(ii), $\E[\Phi(S_{t_b});\,t_b<\tau]\le e^{-gc_aH}CMh_{j_*}$.  Let $i_1=\lc(1-c_k)H\rc$ with a constant $c_k>0$.  Then $h_{j_*}/h_{i_1}\le C^{K+c_kH+1}$, so the probability that $t_b<\tau$ and that some
mutant is left in period $i_1$ or higher at time $t_b$ is at most $CK\exp\bigl(-gc_aH+(K+c_kH+1)\log C\bigr)$.  This tends to $0$ if $c_k$ is small and then $C_H$ is large.

Start again at time $t_b$, from a state without mutants in period $i_1$ or higher, with the function $h$ of scenario II.  In the guard it has the required property for every value of $c(S)$.  By Lemma~\ref{lem:cert}(i) with the guard
as $W$, the mutants ever reach the core with probability at most $CMHh_{i_1}/h_{H+1}\le CKH\,16^{-c_kH+1}\to0$.  By Lemma~\ref{lem:cert}(ii) with $I_0=0$, $\E[\Phi(S_t);\text{core not reached before }t]\to0$ as $t\to\infty$.  So
if the mutants never reach the core, they die out.
\end{proof}

\begin{remark}\label{rem:sim}
The simulation quoted in Section~\ref{sec:open} used a layered graph of this kind with $119$ layers, $454{,}510$ vertices, $r=4$ and $\lambda=1/(1+1.2\,\beta(4))\approx0.013266$.  Started from
$10{,}617$ mutants, the mutants took over in $190$ of $200$ runs and died out in $10$.  Started from these and $441{,}084$ more, they took over in none of $200$ runs.  The edges of this graph have weights, so
our theorems do not cover it, and the simulation only illustrates the mechanism.
\end{remark}
\section{Both failures on one graph}\label{sec:both}

In this section we prove Theorem~\ref{thm:both}.  Let $r_2$ be admissible, $1<r_1<r_2$ and $\beta(r_2)/r_2<\beta(r_1)$.  Choose types
\begin{itemize}
\item for the \emph{core}, $\max(1,\beta(r_2)/r_2)<\oC<\beta(r_1)$;
\item for the \emph{launcher}, $\beta(r_1)<\oL<\beta(r_2)$;
\item for the \emph{guard}, $\oG>\beta(r_2)$, and $\oG<q$ if $\lambda<1/2$.
\end{itemize}
Choose $\cu>1/r_2$ with $\oC>\cu\,\beta(r_2)$.  Apply Lemma~\ref{lem:strip} with the pairs $(r_1,\oC)$, $(r_2,\oC)$, $(r_2,\oL)$ and the scenarios
\begin{itemize}
\item 0: $(1,\{1\},\{\oC,\oL,\oG\})$;
\item I: $(r_1,[1/r_1,1],\{\oL,\oG\})$;
\item II: $(r_2,[1/r_2,\cu],\{\oC,\oG\})$;
\item III: $(r_2,[1/r_2,1],\{\oG\})$.
\end{itemize}
For $\lambda>1/2$ they need $Q>1$, $Q/r_1>\beta(r_1)$ and $Q/r_2>\beta(r_2)$, which hold because $r_2$ is admissible and $r_1<r_2$.  We write $h^0,h^{\mathrm I},h^{\mathrm{II}},h^{\mathrm{III}}$ for the functions in \ref{S1},
and $\zeta$ for the function in \ref{S2}.  In words: as long as mutants are rare in the whole population, they tend to grow in number in the core at both fitness values; in the launcher they tend to grow at fitness $r_2$ and to
die out at fitness $r_1$; in the guard they tend to die out; and at fitness $r_2$ they also tend to die out in the core once they are common.  Let $0<\eps<1/10$.  We prove the theorem with $4\eps$ in place of $\eps$.

\subsection{The graph and the sets}

Let $\log$ be the natural logarithm, $K\to\infty$, and
\[
 L=\lc\log K\rc,\quad F=C_FL,\quad J=\lc3\log_2K\rc,\quad H=C_HK,\quad M=\lc\log^2K\rc ,
\]
with integers $C_F$ and $C_H$.  The constants are chosen in this order: the types; the parameters of the strips and $M_0$; the numbers $w_0,\kappa,t_0,W_1,t_1$ of Section~\ref{sec:density} for the three pairs; $C_F$ and $C_H$; then the constants $C_2,C_5,C_6$ and
those in the times of order $\log K$ below.  At the end $K$ is taken large.
\begin{itemize}
\item Strip $A$, from bottom to top: periods $1,\dots,J$ of type $\oG$ with $\nu=\frac12$, the \emph{cone}, whose layers become wider by the factor $2$ per period towards the bottom; then $F$ periods of type $\oG$ with $\nu=1$, the
\emph{buffer}; then $L$ periods of type $\oL$ with $\nu=1$, the \emph{launcher}.
\item Strip $B$, from bottom to top: $H$ periods of type $\oG$, the guard, and then $K$ periods of type $\oC$, the core, all with $\nu=1$.
\item $G$ consists of $A[M]$ and $B[M]$, joined at the bottoms by the bridge $x_0y_0$ (Figure~\ref{fig:both}).
\end{itemize}
Period $i\le J$ of $A$ has between $M2^{J-i}$ and $CM2^{J-i}$ vertices.  So $|A|\ge c_0MK^3$, $|B|\le CMK$, and $N\ge K^3$ for large $K$.  The share of $B$, the buffer and the launcher together in all vertices tends to $0$.
The number of classes is $|\Gamma|\le CK^3$, and $\log N\le C\log K$.  A failure probability like $K^4e^{-c_1M}$ tends to $0$.

Let $S_1$ consist of the periods $H+\lc K/4\rc,\dots,H+\lc K/2\rc$ of $B$, and let $S_2$ be the union of $S_1$ and the period $J+F+\lc L/2\rc$ of $A$, which is in the middle of the launcher.  So
$|S_2\setminus S_1|\le CM\le C(\log N)^2$.  ``With high probability'' (whp) means with probability tending to $1$ as $K\to\infty$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  res/.style={fill=black!7,draw=black!70,line width=0.5pt},
  mut/.style={fill=blue!55!black,draw=black!70,line width=0.5pt},
  lab/.style={font=\footnotesize,align=left,inner sep=1pt},
  labr/.style={font=\footnotesize,align=right,inner sep=1pt},
  capt/.style={font=\footnotesize,align=center,inner sep=1pt,anchor=north},
  leadb/.style={densely dotted,line width=0.4pt}]
\node[font=\bfseries] at (-3.35,5.35) {a};
\draw[res] (-1.25,0)--(1.25,0)--(0.3,1.7)--(-0.3,1.7)--cycle;
\draw[res] (-0.3,1.7) rectangle (0.3,3.2);
\draw[res] (-0.3,3.2) rectangle (0.3,4.4);
\fill[blue!55!black] (-0.3,3.72) rectangle (0.3,3.88);
\draw[res] (2.6,0) rectangle (3.2,2.4);
\draw[res] (2.6,2.4) rectangle (3.2,4.9);
\fill[blue!55!black] (2.6,3.03) rectangle (3.2,3.65);
\draw[line width=0.9pt] (1.13,0.12)--(2.66,0.12);
\fill (1.13,0.12) circle (1.5pt) (2.66,0.12) circle (1.5pt);
\node[font=\footnotesize] at (1.9,0.36) {$x_0y_0$};
\node[labr,anchor=east] at (-0.42,3.8) {launcher:\\$L$ periods\\of type $\oL$};
\node[labr,anchor=east] at (-0.42,2.45) {buffer:\\$F$ periods\\of type $\oG$};
\node[labr,anchor=east] at (-1.05,0.95) {cone:\\$J$ periods\\of type $\oG$};
\node[lab,anchor=west] at (3.32,4.35) {core:\\$K$ periods\\of type $\oC$};
\node[lab,anchor=west] at (3.32,3.34) {$S_1$};
\node[lab,anchor=west] at (3.32,1.2) {guard:\\$H$ periods\\of type $\oG$};
\node[lab,anchor=west] at (0.42,3.8) {$S_2\setminus S_1$};
\node[font=\footnotesize] at (0,-0.28) {strip $A$};
\node[font=\footnotesize] at (2.9,-0.28) {strip $B$};
\newcommand{\minipic}[7]{
\begin{scope}[shift={(#1,#2)}]
\draw[#3] (-0.5,0)--(0.5,0)--(0.13,0.55)--(-0.13,0.55)--cycle;
\draw[#4] (-0.13,0.55) rectangle (0.13,1.0);
\draw[#5] (-0.13,1.0) rectangle (0.13,1.38);
\draw[#6] (0.75,0) rectangle (1.01,0.78);
\draw[#7] (0.75,0.78) rectangle (1.01,1.58);
\draw[line width=0.6pt] (0.46,0.05)--(0.77,0.05);
\end{scope}}
\newcommand{\starts}[2]{%
\begin{scope}[shift={(#1,#2)}]
\fill[blue!55!black] (-0.13,1.15) rectangle (0.13,1.23);
\fill[blue!55!black] (0.75,0.98) rectangle (1.01,1.18);
\end{scope}}
\node[font=\bfseries] at (5.35,5.35) {b};
\node[font=\footnotesize,anchor=west] at (5.6,5.35) {start $S_2$, fitness $r_1$};
\minipic{6.1}{3.35}{res}{res}{res}{res}{res}\starts{6.1}{3.35}
\minipic{8.55}{3.35}{res}{res}{res}{res}{mut}
\minipic{11.0}{3.35}{mut}{mut}{mut}{mut}{mut}
\node[capt] at (6.35,3.22) {start};
\node[capt] at (8.8,3.22) {launcher dies out,\\core fills up};
\node[capt] at (11.25,3.22) {mutants win};
\draw[->,thick] (7.35,4.05)--(7.8,4.05);
\draw[->,thick] (9.8,4.05)--(10.25,4.05);
\node[font=\bfseries] at (5.35,2.05) {c};
\node[font=\footnotesize,anchor=west] at (5.6,2.05) {start $S_2$, fitness $r_2>r_1$};
\minipic{6.1}{0.2}{mut}{mut}{mut}{res}{res}
\begin{scope}[shift={(6.1,0.2)}]\fill[blue!55!black] (0.75,0.9) rectangle (1.01,1.3);\end{scope}
\minipic{8.55}{0.2}{mut}{mut}{mut}{res}{res}
\begin{scope}[shift={(8.55,0.2)}]\fill[blue!55!black] (0.75,0) rectangle (1.01,0.13);\end{scope}
\minipic{11.0}{0.2}{res}{res}{res}{res}{res}
\node[capt] at (6.35,0.07) {launcher fires,\\$A$ fills up};
\node[capt] at (8.8,0.07) {$c$ has fallen, the\\core is cleared};
\node[capt] at (11.25,0.07) {mutants die out};
\draw[->,thick] (7.35,0.9)--(7.8,0.9);
\draw[->,thick] (9.8,0.9)--(10.25,0.9);
\end{tikzpicture}
\caption{A graph on which fitter mutants lose (Theorem~\ref{thm:both}), schematically.  In dark regions most vertices are mutants, in light regions most are
residents.  (a)~The two strips and the bridge $x_0y_0$, with the bottom layers at the bottom.  The width stands for the number
of vertices in a layer; nothing is to scale.  The set $S_1$ lies in the core, and $S_2$ has one more period, in the
launcher.  (b)~At fitness $r_1$ the mutants in the launcher die out, and those in the core win.  (c)~At fitness $r_2$ they fill the launcher and
then nearly all of $A$.  Most vertices are in the cone, so the mean fitness rises to almost $r_2$, and $c$ falls below the value that
mutants in the core need.  Each course has probability close to $1$.}\label{fig:both}
\end{figure}

\subsection{The two wins}

We show $\fp^{r_2}(S_1)\ge1-4\eps$ and $\fp^{r_1}(S_2)\ge1-4\eps$ for large $K$.

\smallskip
\emph{Start $S_1$, fitness $r_2$.}  Let $t_a=(K+1)t_0+t_1$ as in Lemma~\ref{lem:takeover}.  By Lemma~\ref{lem:speed}, whp no mutant reaches $y_0$ before time $t_a$, if $C_H$ is large.  So up to time $t_a$ all mutants are in $B$ and $c(S_t)\ge1-\eps'$.
Lemmas~\ref{lem:takeover} and~\ref{lem:pi} give the claim; in the second one $n_A=J+F+L\le C\log K$ and $n_B=H+K$, so $C^{n_A+1}16^{-n_B}\to0$.

\smallskip
\emph{Start $S_2$, fitness $r_1$.}  Let $t_a=(K+1)t_0+t_1$ again, now for the pair $(r_1,\oC)$, and let $t_A=C\log K$.  Let $\mathcal A$ consist of $A$ and the periods $1,\dots,\lf H/2\rf$ of $B$.
Take $h^{\mathrm I}$ on both parts, equal to $1$ on both bottom layers, as one function on $\mathcal A$, and $0$ elsewhere.  The terms across the bridge add at most $(C/M)h$ to $(\Lop_ch)(x_0)$ and $(\Lop_ch)(y_0)$.  So for large $M$ the inequality
$\Lop_ch^{\mathrm I}\le-(g/2)h^{\mathrm I}$ holds on $\mathcal A$ for all $c$, except in the last period of $A$ and in the period $\lf H/2\rf$ of $B$.  Let $\tau$ be the first time at which a mutant is in one of these two exceptional periods, and $\sigma$ the first time at which
a mutant is in period $\lf H/2\rf+1$ of $B$.

The mutants that descend from the launcher must pass period $\lf H/2\rf$ of $B$ before they reach period $\lf H/2\rf+1$.  So if $\sigma<\tau$, then the mutant in period $\lf H/2\rf+1$ at time $\sigma$ descends from $S_1$, which lies at least $H/2$ periods higher.
By Lemma~\ref{lem:speed}, the probability that $\sigma<\tau$ and $\sigma\le t_A+t_a$ tends to $0$, if $C_H$ is large.

Before time $\sigma$ no mutant outside $\mathcal A$ is next to $\mathcal A$, so $I=0$.  By Lemma~\ref{lem:cert}(i), used up to the time $\min(\tau,\sigma)$, the probability that $\tau<\sigma$ is at most
\[
 CMh^{\mathrm I}_{J+F+\lc L/2\rc}\Bigl(\frac1{h^{\mathrm I}_{J+F+L}}+\frac1{h^{\mathrm I}_{\lf H/2\rf}}\Bigr)
 \le CM\bigl(16^{-L/2+2}+C^{\log K}16^{-H/2+2}\bigr)\to0,
\]
where the second term refers to the values of $h^{\mathrm I}$ on $B$.  By Lemma~\ref{lem:cert}(ii) the mean of $\Phi$ at time $t_A$, on the event that $t_A<\min(\tau,\sigma)$, is at most $e^{-gt_A/2}CM\,C^{J+F+L}$, which tends to $0$ if the
constant in $t_A$ is large.  So whp $\min(\tau,\sigma)>t_A+t_a$ and there is no mutant in $\mathcal A$ at time $t_A$.  Then none enters $\mathcal A$ before time $t_A+t_a$, because it would have to come from period $\lf H/2\rf+1$ of $B$.
By the remark after Lemma~\ref{lem:speed}, period $H+\lc3K/8\rc$ of $B$ still consists of mutants at time $t_A$ whp, since all
residents are more than $c_0K$ periods away from it at the start.  So from time $t_A$ to $t_A+t_a$ all mutants are in $B$, $c(S_t)\ge1-\eps'$, and Lemmas~\ref{lem:takeover} and~\ref{lem:pi} apply with the pair $(r_1,\oC)$.

\subsection{The loss}

We show that $\fp^{r_2}(S_2)\le4\eps$ for large $K$.  From now on the fitness is $r_2$ and the process starts from $S_2$.

\smallskip
\emph{Step 1: the launcher fires.}  Let $s_0=(L+1)t_0+t_1$, with $t_1$ and $W_1$ from Lemma~\ref{lem:top} for $\eta=\eps$ and $w_0=w_0(\eps)$.  By Lemma~\ref{lem:speed}, whp no mutant of $A$ gets below the buffer before time $s_0$, if $C_F$ is large, and none from $B$ reaches
$y_0$.  So up to time $s_0$ all mutants are in the launcher, the buffer and $B$, and $c(S_t)\ge1-\eps'$.  By Lemma~\ref{lem:growth} with the pair $(r_2,\oL)$, used at most $L+1$ times, and Lemma~\ref{lem:top}, whp every class in the top $w_0$ periods of $A$ has
$z\ge1-\eps$ at time $s_0$.

\smallskip
\emph{Step 2: one ancestor.}  From time $s_0$ on let $Z$ be a neutral process with $Z_{s_0}=S_{s_0}$ and $Z_t\subseteq S_t$, by Lemma~\ref{lem:compare}.  Let $u_*=C_2M\log^2K$ and $s_1=s_0+u_*$, and consider the lines of $Z$ from time $s_1$ back to time $s_0$ that start in $A_+$, the set of
the periods $\ge J/2$ of $A$.
\begin{itemize}
\item \emph{Whp no line from $A_+$ leaves $A$.}  Let $\zeta_{\mathrm{top}}\le16^{-(J+F+L-1)}$ be the value of $\zeta$ on the first layer of the last period of $A$.  Until the line hits $x_0$, the process $\zeta(X_t)-C\zeta_{\mathrm{top}}t$ is a supermartingale, and $\zeta(x_0)=1$.
So the line from $v\in A_+$ hits $x_0$ within time $u_*$ with probability at most $\zeta(v)+Cu_*\zeta_{\mathrm{top}}\le16^{-J/2+2}+Cu_*16^{-J}$.  There are at most $CM2^J$ starting points, and $2^J16^{-J/2}=2^{-J}$.  So the probability that some line from $A_+$ leaves $A$ before time $u_*$ tends to $0$.
\item \emph{Whp all lines from $A_+$ have merged.}  The function $\zeta$ falls by at most a constant factor per period, so $\zeta_{\mathrm{top}}\ge K^{-C}$.  Let $u_0=C\log K$, with a constant so large that $e^{-gu_0}\le\zeta_{\mathrm{top}}$.  Take a line that starts anywhere in $A$, stop it when it leaves $A$, and count $\zeta$ as $0$ from then on.  This only lowers the drift, so by \ref{S2} the drift of $\zeta$ is at most $-g\zeta+C\zeta_{\mathrm{top}}$ as long as the
line is in $A$.  Hence $\E[\zeta(X_{u_0});A\text{ not left before }u_0]\le e^{-gu_0}+C\zeta_{\mathrm{top}}\le C\zeta_{\mathrm{top}}$.  So for a suitable constant $w_1$ the probability that the line has not left $A$ before $u_0$ and is not in the top $w_1$ periods at time $u_0$ is at most $1/8$.  Take two lines.
With probability at least $3/4$ each of them has left $A$ before $u_0$ or is in the top $w_1$ periods at time $u_0$.  If neither has left $A$, then they meet within one further unit of time with probability at least $c_0/M$: the top $w_1$ periods have a bounded number of classes, and the rates
between neighbouring classes are bounded from below, so within half a unit the two lines are in neighbouring classes with probability at least $c_0$, unless they meet earlier, and then one jumps onto the other with probability at least $c_0/M$.  So in each time interval of length
$u_0+1$, given the past and that neither line has left $A$ so far, the two lines meet or one of them leaves $A$ with probability at least $c_0/M$.  Hence the probability that two lines from $A_+$ have not merged by time $u_*$ and neither has left $A$ is at most
$(1-c_0/M)^{\lf u_*/(u_0+1)\rf}\le K^{-c_0C_2}$.  There are at most $(CM2^J)^2$ pairs.  Take $C_2$ large and add the probability of the first item.
\item \emph{The common ancestor is a mutant with probability at least $1-3\eps$.}  Take one fixed line, started in the last period of $A$.  As above, when it arrives at time $s_0$ it has not left $A$ and is in the top $w_0$ periods of $A$ with probability at least $1-\eps-o(1)$, if $w_0$ is large.  The probability that it has not jumped at all is at most $e^{-\delta u_*}$.  Let $v$ be a class other than those of $x_0$ and $y_0$.  On the
event that the line has jumped at least once and ends in $v$, all $M$ copies in $v$ are equally likely as its end, because its last jump into $v$ goes to a uniformly random copy, and a line stays at each of these copies equally long in law.  The lines are independent of the state at time $s_0$, and whp in every class of the
top $w_0$ periods at least the share $1-\eps$ of the copies are mutants.  So this line ends at a mutant with probability at least $(1-\eps)(1-\eps-o(1))-o(1)$.
\end{itemize}
If the last event happens and all lines from $A_+$ have merged, then $A_+\subseteq Z_{s_1}$.  So this has probability at least $1-3\eps$ for large $K$.  Call it the good event of Step 2.

\smallskip
\emph{Step 3: $A$ stays mutant.}  Let $U_t=A\setminus Z_t$ for $t\ge s_1$, and $\Phi^0=\sum_{x\in U_t}h^0(x)$.  Condition on the past up to $s_1$, and let the good event of Step 2 have happened; all probabilities in this step are conditional in this sense.  Then
$\Phi^0(s_1)\le\sum_{i\le J/2}CM2^{J-i}h^0_i\le CM2^Jh^0_{\lc J/2\rc}$.  Residents enter $A$ only over the bridge, and $I_0\le C/M$.  Let $s_3=C_5(H+K)$.  By Lemma~\ref{lem:cert}(i) at $r=1$, the set $U_t$ reaches the last period of $A$ before time $s_3$ with probability at most
$C(M2^Jh^0_{\lc J/2\rc}+s_3)/h^0_{J+F+L}\to0$.  By (ii), for $t\ge s_2:=s_1+C\log K$, $\E[|U_t|;\text{last period not reached}]\le C\,\E[\Phi^0(t);\text{last period not reached}]\le C$.

Let $\eta_1>0$ be a small constant, and look at the times $s_2,s_2+\eta_1,s_2+2\eta_1,\dots$ up to $s_3$.  There are at most $CK/\eta_1$ of them, and at each one the probability that the residents have not yet reached the last period of $A$ and that $|U_t|>\eta_1N$ is at most $C/(\eta_1N)$.  The
probability that they reach it before time $s_3$ was bounded above, and is added once.  Between two of these times, and after the last one, at most $2\eta_1N$ updates happen, except with probability $e^{-c_0\eta_1N}$.  Since $N\ge K^3$, whp $|A\setminus S_t|\le|U_t|\le3\eta_1N$ for all $t\in[s_2,s_3]$.
With $|B|\le\eta_1N$ this gives $c(S_t)\le1/(r_2-4(r_2-1)\eta_1)\le\cu$ on $[s_2,s_3]$.  Counted from the start, this holds with probability at least $1-3\eps-o(1)$.

\smallskip
\emph{Step 4: $B$ is cleared.}  Use $h^{\mathrm{II}}$ in $B$ and $\Phi=\sum_{x\in S_t\cap B}h^{\mathrm{II}}(x)$.  At time $0$, $\Phi\le CMh^{\mathrm{II}}_{H+\lc K/2\rc}$.  For every value of $c(S)$, and also in the last period, $\Lop_ch^{\mathrm{II}}\le C_9h^{\mathrm{II}}$ with a constant $C_9\ge1$.  So
$e^{-C_9t}(\Phi(S_t)+C/M)$ is a supermartingale up to time $s_2$.  Since $s_2\le C\log^4K$,
\[
 \E\,\Phi(S_{s_2})\le e^{C\log^4K}h^{\mathrm{II}}_{H+\lc K/2\rc},
\]
and a mutant is in the last period of $B$ before time $s_2$ with probability at most
\[
 e^{C\log^4K}h^{\mathrm{II}}_{H+\lc K/2\rc}/h^{\mathrm{II}}_{H+K}\to0 .
\]
From $s_2$ on let $\tau$ be the first time at which a mutant is in the last period of $B$ or $c(S_t)>\cu$.  Before $\tau$ scenario II applies.  By Lemma~\ref{lem:cert}(i) the probability that mutants reach the last period of $B$ in $[s_2,s_3]$, no later than the first time from $s_2$ on at which
$c(S_t)>\cu$, is at most $(e^{C\log^4K}h^{\mathrm{II}}_{H+\lc K/2\rc}+Cs_3)/(c_0h^{\mathrm{II}}_{H+K})+o(1)\to0$.  By (ii), $\E[\Phi(S_{s_3});s_3<\tau]\le e^{-g(s_3-s_2)}e^{C\log^4K}C^{H+K}+C\le2C$ if $C_5$ is large.  With Step 3: with probability at least $1-3\eps-o(1)$ no mutant of $B$ is
in a period $\ge H/2$ at time $s_3$.

\smallskip
\emph{Step 5: the mutants in $A$ die before they can use $B$ again.}  Let $\theta=h^{\mathrm{III}}_{i+1}/h^{\mathrm{III}}_i$ in the guard, one constant $\ge16$.  So $h^{\mathrm{III}}=\theta^H$ on the first layer of the core.  Let $\mathcal G$ be the set of the states $S$ with
$S\cap B\subseteq\text{guard}$ and $\Phi_B(S):=\sum_{x\in S\cap B}h^{\mathrm{III}}(x)\le\theta^{3H/4}$.  By Step 4 the state at time $s_3$ is in $\mathcal G$ with probability at least $1-3\eps-o(1)$, since $CMH\theta^{H/2+1}\le\theta^{3H/4}$.  Let $t_*=C_6H$, and consider successive
\emph{rounds} of length $3t_*$.  We show, for every start in $\mathcal G$:
\begin{enumerate}[label=(\Alph*)]
\item\label{roundA} the probability that during a round a mutant reaches the core, or that $\Phi_B>\theta^{3H/4}$ after the round, is at most $P_{\mathrm{bad}}=C\theta^{-H/4}$;
\item\label{roundB} the mutants are extinct after the round with probability at least $P_{\mathrm{ext}}=e^{-C\log^4K}$.
\end{enumerate}
Call a round bad if a mutant reaches the core during it or if it ends outside $\mathcal G$.  Given a start in $\mathcal G$, this has probability at most $P_{\mathrm{bad}}$.  By \ref{roundB} and the Markov property, the probability that the first $i$ rounds are not bad and leave some mutant is at most
$(1-P_{\mathrm{ext}})^i$.  Summing over the first bad round we see that, from a start in $\mathcal G$, a bad round ever happens with probability at most
$\sum_{i\ge0}(1-P_{\mathrm{ext}})^iP_{\mathrm{bad}}=P_{\mathrm{bad}}/P_{\mathrm{ext}}\to0$.  If there is no bad round, then no mutant ever reaches the core, and the mutants do not take over.  So $\fp^{r_2}(S_2)\le3\eps+o(1)\le4\eps$ for large $K$.

Lemma~\ref{lem:cert}(ii) bounds a mean only on the event that the boundary has not been reached.  So the probability of reaching it is added each time below.

\smallskip
\emph{Proof of \ref{roundA}.}  Use Lemma~\ref{lem:cert} with $B$ as the set $A$, with the guard as $W$, and with $h^{\mathrm{III}}$, valid for every $c(S)$, and $I_0\le C/M$.  Let $\tau$ be the first time at which a mutant is in the core.  By (i), $\P(\tau\le3t_*)\le C(\theta^{3H/4}+3t_*)/\theta^H$.  By (ii),
$\P(3t_*<\tau\text{ and }\Phi_B>\theta^{3H/4}\text{ at time }3t_*)\le(e^{-3gt_*}\theta^{3H/4}+C/M)/\theta^{3H/4}$.  Both are at most $C\theta^{-H/4}$ if $C_6$ is large.

\smallskip
\emph{Proof of \ref{roundB}.}  \emph{First part, up to time $t_*$.}  By (ii), $\E[\Phi_B(S_{t_*});t_*<\tau]\le e^{-gt_*}\theta^{3H/4}+C/M\le C/M$ for large $C_6$, and $\P(\tau\le t_*)\le P_{\mathrm{bad}}$.  Since $h^{\mathrm{III}}$ is bounded from below, there is no mutant in $B$ at time
$t_*$ with probability at least $1-C/M-P_{\mathrm{bad}}\ge3/4$.

\emph{Second part.}  Given this, consider the following list of updates: $y_0\to x_0$; then along a path from $x_0$ upwards, layer by layer, through the cone into the buffer; then through a spanning tree of the subgraph induced by the buffer and the launcher, which is connected by
Section~\ref{sec:layered}, such that each vertex of the buffer and the launcher is updated once, always from a vertex that an earlier entry of the list has made resident.  (The vertex of the buffer at which the path arrives is the root of the tree and is not updated again.)  The list has
$n\le CJ+CM(F+L)\le C\log^3K$ entries.  All degrees are at most $CM$, so, whatever has happened before, a given update from a resident is the next update with probability at least $c_0/(NM)$.  So with probability at least $(c_0/(NM))^n\ge e^{-C\log^4K}$ the next $n$ updates are exactly
those of the list.  The times of the updates are independent of which updates are chosen, so this happens before time $2t_*$ with probability at least
$\frac12e^{-C\log^4K}$, because a Poisson variable with mean $Nt_*$ is at least $n$ with probability at least $1/2$.  When the list is finished, $B$, the launcher and the buffer contain no mutant.

\emph{Third part.}  Start again at that moment; at least the time $t_*$ is left in the round.  All mutants are in the cone.  Combine $h^{\mathrm{III}}$ of $A$ and $h^{\mathrm{III}}$ of $B$ into one function $h$ on $V$; both are $1$ on the bottom layers.  In $(\Lop_ch)(x_0)$ and
$(\Lop_ch)(y_0)$ the terms across the bridge add at most $(C/M)h$, so $\Lop_ch\le-(g/2)h$ on the cone, the buffer and the guard, for all $c$.  Now $\Phi$ is at most $CM2^J\sum_{i\le J}2^{-i}\theta^i\le CM\theta^J$.  Let $\tau'$ be the first time at which a mutant is in the launcher or the
core.  By Lemma~\ref{lem:cert}(i) with $V$ as the set $A$ and $I=0$, $\P(\tau'<\infty)\le CM\theta^J/\theta^{J+F}\to0$, since $F\ge\log K$, and $H>J+F$ for large $K$.  By (ii), the mean of $\Phi$ after a further time $t_*$, on the event that $\tau'$ has not been reached, is at most
$e^{-gt_*/2}CM\theta^J\to0$.  So after this time the mutants are extinct with probability $1-o(1)$, and they stay extinct until the end of the round.  In total $P_{\mathrm{ext}}\ge\frac34\cdot\frac12e^{-C\log^4K}(1-o(1))$, which is at least $e^{-C\log^4K}$ with a larger $C$.\qed
\section{Strong suppression, large fitness, and equal mixing}\label{sec:further}

\begin{proof}[Proof of Corollary~\ref{cor:suppress}]
Take one strip of $K$ periods of a type $\oG>\beta(r)$, with $\oG<q$ if $\lambda<1/2$, with $\nu=1$ and a constant $M$.  By \ref{S1} for the scenario $(r,[1/r,1],\{\oG\})$ and Lemma~\ref{lem:cert}(i) with $I=0$, a mutant that starts in period $i$ has descendants in the last period at
some time with probability at most $C16^{-(K-i)}$, and by Lemma~\ref{lem:cert}(ii) the mutants die out if they never reach it.  A period has at most $CM$ vertices.  So for a uniformly random start the fixation probability is at most $\frac1N\sum_iCM\,C16^{-(K-i)}\le C/N$.
\end{proof}

\begin{proposition}\label{prop:ratio}
Let $G$ be connected and let $\varrho$ be the largest value of $d_x/d_y$ over all ordered pairs $(x,y)$ of adjacent vertices.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $r\ge\varrho^2$, then for every $\lambda\in[0,1]$ and every $S$ we have $\fp^r(S)\ge\sum_{x\in S}d_x/\sum_xd_x$, and the mean absorption time is at most $N^6$ steps.
\item If $\lambda\ge1/2$ and $r\ge1+(\varrho-1)(2\lambda-1)/\lambda$, then $\fp^r(S)\ge|S|/N$ for every $S$.
\end{enumerate}
\end{proposition}

\begin{proof}
(In \cite[Theorem~4.3]{BHMN26} the case $r\ge(\max_xd_x/\min_xd_x)^2$ is treated in the same way, edge by edge.  Here we compare only the degrees of adjacent vertices.)  Let $x$ be a mutant and $w$ a resident next to it.  By \eqref{eq:rates} the update $x\to w$ has rate at least
$\lambda rc/d_x+\delta/d_w$ and the update $w\to x$ has rate at most $\lambda c/d_w+\delta/d_x$.

(a) Multiply the first rate by $d_w$ and the second by $d_x$.  The difference is at least $\lambda c(rd_w/d_x-d_x/d_w)\ge0$.  So $Y=\sum_{x\in S_t}d_x$ is a bounded submartingale, and at absorption it is $0$ or $\sum_xd_x$.  In a state with both types some vertex changes its type in the next step with
probability at least $1/(N(N-1))$, and then $Y$ changes by at least $1$.  So if $Y_t$ is the value of $Y$ after $t$ steps and $T$ is the absorption time, then
$\E[Y_{(t+1)\wedge T}^2-Y_{t\wedge T}^2]\ge\P(T>t)/(N(N-1))$.  Since $Y^2\le N^2(N-1)^2$, summing over $t$ gives $\E[T]\le N^3(N-1)^3$.

(b) The first rate minus the second is at least $(\lambda rc-\delta)/d_x-(\lambda c-\delta)/d_w$.  Since $rc\ge1$, the first numerator is at least $\lambda-\delta\ge0$.  If $\lambda c\le\delta$ the difference is not negative.  If $\lambda c>\delta$, the quotient $(\lambda rc-\delta)/(\lambda c-\delta)$ is smallest at
$c=1$, where it equals $(\lambda r-\delta)/(\lambda-\delta)\ge\varrho$.  So $|S_t|$ is a bounded submartingale, which ends at $0$ or $N$, and its mean at absorption, $N\fp^r(S)$, is at least $|S|$.
\end{proof}

For $\lambda=1/2$ we do not know whether the fixation probability is monotone in general.  For $r$ close to $1$ it is, and here the bound on $r$ depends only on $N$.

\begin{proposition}\label{prop:half}
Let $\lambda=1/2$, let $G$ be a connected graph with $N\ge2$ vertices, and let $1\le r\le e^{2/(N(N-1))}$.  Then $\fp^r(S\cup\{v\})>\fp^r(S)$ for every $S$ and every $v\notin S$, and $\fp^{r'}(S)>\fp^r(S)$ for every
$r'>r$ and every $S$ other than $\emptyset$ and $V$.
\end{proposition}

\begin{proof}
Let $x$ be a mutant and $w$ a resident next to it.  By \eqref{eq:rates} the updates $x\to w$ and $w\to x$ have the rates $\frac12A$ and $\frac12A'$ with
\[
 A=\frac{rc}{d_x}+\frac{r}{d_w+(r-1)m_w},\qquad A'=\frac{c}{d_w}+\frac{1}{d_x+(r-1)m_x}.
\]
Since $1/r\le c\le1$ and $0\le m_y\le d_y$, we have $A'\le\frac1{d_x}+\frac1{d_w}\le A$ and $A\le\frac r{d_x}+\frac r{d_w}\le r^2A'$.  So if $p$ and $q$ are the probabilities that the number of mutants grows and that it falls in the next step, then
$q\le p\le r^2q$ in every state.  By the first inequality $|S_t|$ is a submartingale, and $\fp^r(S)\ge|S|/N$.  For the other one put $\vartheta=2\log r$ and
\[
 U(k)=\frac{\sum_{j<k}e^{-\vartheta j}}{\sum_{j<N}e^{-\vartheta j}}\qquad(0\le k\le N).
\]
If $|S_t|=k$, then the mean change of $U(|S_t|)$ in the next step is a positive multiple of $pe^{-\vartheta k}-qe^{-\vartheta(k-1)}=e^{-\vartheta k}(p-r^2q)\le0$.  So $U(|S_t|)$ is a supermartingale with $U(0)=0$ and $U(N)=1$, and $\fp^r(S)\le U(|S|)$.

We show that $U(k)<(k+1)/N$ for $0\le k<N$.  Let $\mathcal J$ take the values $j=0,\dots,N-1$ with probabilities proportional to $e^{-\vartheta j}$.  Then $U(k)=\P(\mathcal J<k)$, and the derivative of $U(k)$ with respect to $\vartheta$ is
$-\operatorname{Cov}(\one_{\mathcal J<k},\mathcal J)$.  By the Cauchy--Schwarz inequality this is at most $\frac12\cdot\frac{N-1}2$, with strict inequality for $\vartheta>0$.  For $\vartheta=0$ we have $U(k)=k/N$.  So $U(k)<\frac kN+\frac{\vartheta(N-1)}4\le\frac{k+1}N$ if
$0<\vartheta\le\frac4{N(N-1)}$, which is our assumption on $r$.  Hence $\fp^r(S\cup\{v\})\ge\frac{|S|+1}N>U(|S|)\ge\fp^r(S)$.

Now let $r'>r$, and let $f=\fp^r$, which is strictly increasing in the set by what we have proved.  When $r$ is replaced by $r'$ in one step, then in each pool from which the parent is drawn a mutant becomes at least as likely as before, and given the type of the parent the rest of
the step does not change.  A mutant as parent never makes the set smaller and a resident never makes it larger.  So at fitness $r'$ the mean of $f(S_{t+1})$ given $S_t$ is at least $f(S_t)$.  It is larger if $S_t\ne\emptyset,V$, because then in a Bd step both types are in the
pool and some mutant has a resident neighbour.  So $f(S_t)$ is a submartingale at fitness $r'$ whose mean grows in the first step, and $\fp^{r'}(S)>f(S)$.
\end{proof}

\section*{Checks and formal proofs}

Theorem~\ref{thm:trees}, the upper bounds of Theorem~\ref{thm:dichotomy}, Theorem~\ref{thm:near} and Lemmas~\ref{lem:expand} and~\ref{lem:peak} are also proved formally in Lean~4 with the library Mathlib \cite{Mat20}; the definitions behind the formal statements are in the file \texttt{Mixed/Model.lean}.
The other results rest on the proofs in this paper.  With programs in exact rational arithmetic we checked the inequalities
\ref{S1}--\ref{S3} layer by layer on complete strips of the kind used in Section~\ref{sec:both}, for two choices of all parameters, one with $\lambda=1/50$ and one with $\lambda=99/100$.  On random small graphs we checked the bounds for one step in Lemma~\ref{lem:cert} and Proposition~\ref{prop:ratio}, and the bound \eqref{eq:Tpimin}.
The numbers in Example~\ref{ex:tree} were computed by two programs that were written separately, both with exact residuals; one of them is in the repository named below.

For the search on small graphs we solved the linear equations for $\fp^r(S)$ for all connected graphs with $2$ to $7$ vertices, $\lambda\in\{0.01,0.1,0.2,\dots,0.9,0.99\}$
and $r\in\{1,1.01,1.1,1.25,1.5,2,3,5,10\}$, and for all $11{,}117$ connected graphs with $8$ vertices, $\lambda\in\{0.01,0.25,0.5,0.75,0.99\}$ and $r\in\{1,1.1,1.5,3,10\}$.  All differences $\fp^r(S\cup\{v\})-\fp^r(S)$ with $v\notin S$, and all differences
$\fp^{r'}(S)-\fp^r(S)$ for consecutive values $r<r'$ and $S\ne\emptyset,V$, are positive.  The smallest one is about $2.16\cdot10^{-11}$.  It belongs to the star with $8$ vertices, $\lambda=0.99$ and $r=10$, when the centre is added to the set of all leaves.
The program in the repository works in double precision.  Other programs, written separately, confirmed all signs in exact integer arithmetic, by exact solutions for at most $6$ vertices and by rigorous error bounds for $7$ and $8$.

The programs, their output and the formal proofs are in the repository
\url{https://github.com/ZackaryLoevseth/mixed-updating} (tag \texttt{v1}); the formal proofs are in its folder \texttt{lean}.

\section*{Use of AI tools}
I did this work with an AI workflow that I designed and run.  In it, Anthropic's Claude found most of the constructions and wrote most of the proofs, including the formal ones, the programs and the text; OpenAI's GPT found Theorem~\ref{thm:near}(b), Proposition~\ref{prop:half}, the proof of
Lemma~\ref{lem:second} and the tree of Example~\ref{ex:tree}.  GPT checked all proofs in the text, which led to repairs in the proofs of Theorem~\ref{thm:both} and of Lemmas~\ref{lem:cert} and~\ref{lem:growth}; Google's Gemini then checked the proofs of the statements that have no formal proof, in seven copies of the text into each of which one error had been put on purpose; it found all seven errors, and a few small gaps in Sections~\ref{sec:tools} and~\ref{sec:strips}--\ref{sec:more}, which are repaired.  The formal proofs were checked by Lean.

\end{document}